\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Rough character sums at the conductor and the Liouville function on n² + 1},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\E}{\mathbb E}

\newcommand{\Prob}{\mathbb P}

\newcommand{\EX}{\mathbb E_X}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\cY}{\mathcal Y}

\newcommand{\pcs}[2]{\left(\frac{#1}{#2}\right)_4}

\newcommand{\dint}{\int_{\R}}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Rough character sums at the conductor\\[4pt]and the Liouville function on $n^2+1$\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $X<n\le2X$ and, for example, suppose that $n^2+1$ is
squarefree and $16\mid n$. Take the quartic Dirichlet character
of conductor $n^2+1$ defined by the primary Gaussian integer
$1-ni$. We sum this character over integers $m$ with no
prime factor up to $y=\log X$, using a nonzero, nonnegative smooth weight supported
in $X^2/y^{2a}<m<X^2/y^a$ for $0<a\le 1/100$.
We square the sum without conjugation. At the omitted primes
we form a phase by dividing a shifted partial Euler product
by its conjugate. Which power of this phase recovers
$\lambda(n^2+1)$?

In our normalization the answer is the second power.
For $N\to\infty$, $N\le(\log y)^{2-\delta}$ with fixed
$0<\delta<2$, averaging over $N$ consecutive Mellin
frequencies gives a positive constant times the sign, with mean absolute
error $O(N^{-1/2})$. Every other fixed real power gives a limit
of zero. For $N=\lfloor\log y\rfloor$, changing the power
by $t/\sqrt{\log\log y}$ multiplies the main term by
$e^{-t^2}$. We also obtain a Gaussian limit for the error
in recovering the root number and a Dickman tail for the
second moment with conjugation.

We allow $y\le(\log X)^c$ for any fixed $c<17/15$. A
variant for all $n$ tests square divisors $b^2$ only for
$b\le(\log y)^3$. The proof uses a mean square estimate
for truncating the sieve at the conductor, quartic reciprocity
and a calculation with random Euler products. The mean of
the Liouville sign remains to be determined.
\end{abstract}
\tableofcontents
\clearpage
\section{A square of a character sum}\label{sec:observation}

A primitive character determines its root number by a complete
Gauss sum. For a quartic character the square of this number
can carry the parity of the number of prime factors of the
conductor. Can one still read this parity from a sum taken
strictly below the conductor, with all multiples of the small
primes removed?

Consider first a multiple $n$ of 16 for which $q=n^2+1$ is
squarefree. The Gaussian integer $1-ni$ is primary, of norm
$q$. Let $\chi_n(m)=(m/(1-ni))_4$ be the quartic symbol
restricted to the rational integers. Its root number $w_n$
satisfies
\begin{equation}\label{eq:firstsign}
        \frac{1+ni}{\sqrt q}\,w_n^2=\lambda(n^2+1),
        \qquad \lambda(m)=(-1)^{\Omega(m)},
\end{equation}
where $\Omega$ counts prime factors with multiplicity.
Our convention for the symbol and a proof of
\eqref{eq:firstsign} are given in Section~\ref{sec:local}.

Here is an example of the recovery formula. Use the same
integers $m$ for every $n$ and every frequency $j$. For
$X<n\le2X$ put
\[
  y=\log X,\quad S=\log y,\quad N=\lfloor\sqrt S\rfloor,\quad
  t_m=\frac{\log(m/X^2)}{S},\qquad u_m=\frac{\log m}{S}.
\]
Fix a nonnegative smooth function $g$, not identically zero,
with compact support in $(-2a,-a)$ for fixed $0<a\le 1/100$. Write $P^-(m)$ for the least prime factor, taking
$P^-(1)=\infty$. Define
\begin{equation}\label{eq:observation}
 D_j=\sum_{P^-(m)>y}\frac{\chi_n(m)}{\sqrt m}g(t_m)e^{ij t_m},
 \qquad
 \Psi_j=\prod_{p\le y}
 \frac{1-\ov{\chi_n(p)}e^{-ij u_p}/\sqrt p}
      {1-\chi_n(p)e^{ij u_p}/\sqrt p}.
\end{equation}
Only $X^2/y^{2a}<m<X^2/y^a$ occur. There is a constant
$M(g)>0$ such that
\begin{equation}\label{eq:example}
 \frac{i}{N}\sum_{j=1}^N \Psi_j^2D_j^2
       =M(g)\lambda(n^2+1)+O_{L^1}(N^{-1/2}).
\end{equation}
Here the norm is the mean absolute value over the indicated
$n$. Replacing $\Psi_j^2$ by $1$ or by $\Psi_j$ gives
$O_{L^1}(N^{-1/2})$ for the whole left hand side. Thus the
square of a sum over integers with no small prime factor can
be sensitive to the small primes even when the question is
only whether its average over frequencies tends to zero.

For general $n$, the exact square part of $n^2+1$ need
not enter the observation. In Section~\ref{sec:sign} we
choose the largest $b\le S^3$ with $b^2\mid n^2+1$
and bound the size of the observed sum by projection
onto a disk. The resulting formula gives a criterion
for the mean of $\lambda(n^2+1)$ over all $n$.

\subsect{The family}
We give the general results on a fixed progression. For given
$e\in\{0,1\}$ and odd $d\ge1$ put
\[
   D=2^ed^2,\qquad q=\frac{n^2+1}{D},\qquad
   Q_D=16D\prod_{p\mid 2D}p^2 .
\]
Fix a class modulo $Q_D$ on which $q$ is an odd integer and
$p^2\nmid q$ for $p\mid 2D$. We call such a class admissible.
We allow $p\mid (d,q)$. On this class retain only
\begin{equation}\label{eq:family}
                   X<n\le2X,\qquad q\ \text{squarefree}.
\end{equation}
There are $\asymp_D X$ retained integers for large $X$.
We use probability measure on them, writing $\EX$ for its
expectation and $\|\cdot\|_{r,X}$ for its $L^r$ norm. For
$D=1$ the first example uses a union of four such classes.

There is a fixed divisor $h$ of $n+i$ of norm $D$ such that
$c_n=(n+i)/h$ is primary. Put
\begin{equation}\label{eq:root}
  \chi_n(m)=\pcs{m}{c_n},\quad
  w_n=\frac{i^{-\kappa}}{\sqrt q}\sum_{a\bmod q}
                    \chi_n(a)e^{2\pi i a/q},\quad
  U_n=(-1)^e\frac{\ov{c_n}}{|c_n|},
\end{equation}
where $\kappa\in\{0,1\}$ is given by $\chi_n(-1)=(-1)^\kappa$.
The character is primitive of conductor $q$, $\kappa$ is
constant on the progression, $|w_n|=1$ and
\begin{equation}\label{eq:sign}
                         U_n w_n^2=\lambda(n^2+1).
\end{equation}
In the example $h=i$, $\kappa=0$ and $U_n=i+O(X^{-1})$.

\subsect{The observations}
From now on set
\begin{equation}\label{eq:size}
   L=\log X,\qquad y=y(X)\longrightarrow\infty,\qquad
   y\le L^c,\qquad 1<c<17/15,\qquad S=\log y .
\end{equation}
The exponent $c$ is fixed. Keep $u_m,t_m$ and
\eqref{eq:observation}, allowing any fixed $g\in C_c^\infty(\R)$.
For real powers of $\Psi_j$ use the difference of the
logarithms in \eqref{eq:observation}, summed over $p$, with
$\log(1-z)=-\sum_{k\ge1}z^k/k$ for $|z|<1$.
This convention also applies to subproducts.
The correction from the functional equation is
\begin{equation}\label{eq:gamma}
 C_n(z)=\left(\frac{q}{\pi X^2}\right)^{z/S}
 \frac{\Gamma((1/2+\kappa+z/S)/2)}
      {\Gamma((1/2+\kappa-z/S)/2)},\qquad |C_n(ij)|=1.
\end{equation}
Our statistic at frequency $j$ and real power $\alpha$ is
\begin{equation}\label{eq:V}
        V_{\alpha,j}=U_n\,\Psi_j^\alpha
                       \big(\ov{C_n(ij)}D_j\big)^2.
\end{equation}
\begin{thm}\label{thm:bessel}
Fix $0<\delta<2$ and let $1\le N\le S^{2-\delta}$ be integral.
For every fixed integer $\alpha$ and all $|a_n|\le1$,
\begin{equation}\label{eq:bessel}
 \sum_{j=1}^N\big|
     \EX a_n V_{\alpha,j}
       -\ind_{\alpha=2}M(g)\EX a_n\lambda(n^2+1)
              \big|^2\ll_{\alpha,D,g,c,\delta}1 .
\end{equation}
The constant $M(g)$ is given by \eqref{eq:constant} below.
It is positive for every real, nonnegative, nonzero $g$ with
support in $[-1/50,1/50]$.
\end{thm}

For a given weight, the number of discrepancies exceeding
$\eps$ in modulus is $O(\eps^{-2})$, independently of the
number of frequencies. Alternatively we may combine the
frequencies first. For any complex $b_1,\ldots,b_N$ the
equivalent bound is
\begin{equation}\label{eq:dual}
 \left\|\sum_{j=1}^N b_j\big(V_{\alpha,j}
       -\ind_{\alpha=2}M(g)\lambda(n^2+1)\big)\right\|_{1,X}
                  \ll\left(\sum_{j=1}^N|b_j|^2\right)^{1/2}.
\end{equation}
This follows by taking suprema over $a_n$ and over the unit
ball of $\ell^2$ in either order. The weight may depend on
the signs.

\begin{thm}\label{thm:window}
Let $N\to\infty$ in the range of Theorem~\ref{thm:bessel}.
Put $R=\min(N,S)$ and let $\Phi$ be the subproduct of $\Psi_0$
over $p\le y^{1/N}$. For every fixed $B>0$,
\begin{equation}\label{eq:window}
 \sup_{|\tau|\le B}\left\|
 \frac1N\sum_{j=1}^N V_{2+\tau,j}
       -M(g)\lambda(n^2+1)\Phi^\tau R^{-\tau^2}
                      \right\|_{1,X}\longrightarrow0 .
\end{equation}
\end{thm}

For example, take $N=\lfloor S\rfloor$. For fixed $t\in\R$,
$\tau=t/\sqrt{\log S}$ gives the main term
$M(g)e^{-t^2}\lambda(n^2+1)$ up to $o(1)$, since only a
bounded set of primes enters $\Phi$. Every fixed nonzero
$\tau$ gives a limit of zero in mean absolute value. For
smaller $N$, the phase from the primes with $\log p\le S/N$
can persist across the entire average.

\subsect{Removing known factors}
One may replace $U_n$ throughout by $(-1)^eh/|h|$. For
$N\le S^{2/3}$ one may also omit $C_n(ij)$ in
Theorems~\ref{thm:bessel} and~\ref{thm:window}.
Indeed $\EX|D_j|^2\ll1$ by Proposition~\ref{prop:reduction}
below. The change in the left hand side of \eqref{eq:dual},
for $\sum|b_j|^2=1$, is
$O_g(\sqrt N/X+N^{3/2}/S)$ by \eqref{eq:gamma} on this
shorter range. In \eqref{eq:window} it costs
$O_g(X^{-1}+N/S)$. This proves \eqref{eq:example} from
Theorem~\ref{thm:bessel} by taking $b_j=1/N$.

\subsect{The constant}
Use the bilateral Laplace transform
$\wh g(z)=\int_{\R}g(v)e^{-zv}\dd v$. Put
\[
 K(z)=\int_0^1(e^{zv}+e^{-zv}-2)\frac{\dd v}{v},
                   \qquad \phi(t)=\exp K(it).
\]
Then
\begin{equation}\label{eq:constant}
 M(g)=\int_{\R^2}\wh g(it)\wh g(is)
              \frac{\phi(t)^2\phi(s)^2}{\phi(t-s)}
                     \frac{\dd t\,\dd s}{(2\pi)^2}.
\end{equation}
The quotient is positive and integrable since
$\phi(t)\asymp(1+t^2)^{-1}$. In fact, for bounded $u$,
\begin{equation}\label{eq:Kdecay}
                 |\exp K(u+it)|\asymp_u (1+t^2)^{-1}
\end{equation}
uniformly on compact sets of $u$. Compare real parts with
$u=0$ and integrate $\cos x/x$ by parts for $x\ge1$.
We give a quantitative positivity check, so the support
in the example can be fixed numerically. Write
$f(t)=\min(1,|t|^{-4})$, with $f(0)=1$. Then
\begin{equation}\label{eq:phi}
 e^{-t^2/2}\le\phi(t),\qquad \phi(t)^2\le f(t),\qquad
                   1/\phi(t)\le9(1+t^2).
\end{equation}
The first bound follows from $1-\cos x\le x^2/2$.
For $|t|\le2$, $\log\phi(t)\le -t^2/2+t^4/48\le-5t^2/12$
so $t^2\phi(t)\le12/(5\exp(1))<1$, and the first bound gives
$1/\phi(t)\le e^2$. For $t\ge2$ use
\[
  \log(t^2\phi(t))=-2\gamma-2\int_t^\infty\frac{\cos x}{x}\dd x,
  \qquad
  \left|\int_t^\infty\frac{e^{ix}}{x}\dd x\right|\le 1/t .
\]
The identity follows from the cosine integral formula
for Euler's constant. The bound follows on writing
$1/x=\int_0^\infty e^{-ux}\dd u$, first with a finite
upper endpoint in $x$, and using $|u-i|\ge1$.
Now $1/2<\gamma<0.59$ gives \eqref{eq:phi}.

Let $Q(t,s)=\phi(t)^2\phi(s)^2/\phi(t-s)$.
Its integral is at least $\pi$ by the first bound and
$\phi\le1$. For $|x|,|y'|\le b=1/50$, by \eqref{eq:phi}
\begin{align*}
 \int_{\R^2} Q(t,s)(1-\cos(tx+sy'))\dd t\,\dd s
 &\le9\int_{\R^2}f(t)f(s)(1+(t-s)^2)
                    (1-\cos(tx+sy'))\dd t\,\dd s\\
 &\le9(4F^2 b^2+2\pi F b)=256b^2+48\pi b<\pi ,
\end{align*}
where $F=\int f=\int t^2 f(t)\dd t=8/3$. For the second
inequality expand the cosine of the sum. The part from
$1+t^2+s^2$ uses $1-\cos(tx)\cos(sy')\le
(1-\cos(tx))+(1-\cos(sy'))$, with
\[
 \int f(t)(1-\cos(tx))\dd t\le Fb^2/2,\qquad
 \int t^2 f(t)(1-\cos(tx))\dd t
       \le\int_{\R}\frac{1-\cos(tx)}{t^2}\dd t=\pi|x|.
\]
The mixed term $-2ts$ costs at most $2F^2 b^2$ inside
the factor 9, by $|\int t f(t)\sin(tx)\dd t|\le Fb$.
Hence the Fourier transform of $Q$ is real by simultaneous
reflection and strictly positive on the specified square.
Integrating against $g\otimes g$ proves the assertion about
$M(g)$.

\section{The root number and the two second moments}\label{sec:laws}

To distinguish a distributional assertion from an assertion
about the sign, write
\begin{equation}\label{eq:Y}
 Y_j=\ov{w_n}\,\ov{C_n(ij)}\Psi_jD_j,\qquad
 V_{2+\tau,j}=\lambda(n^2+1)\Psi_j^\tau Y_j^2 .
\end{equation}
We will determine a limiting process for $Y_j$. Even the
marginal distribution of $w_n^2$ would involve the mean of the
sign in \eqref{eq:sign}. No independence between $w_n$ and
$Y_j$ is assumed.

Let $Z,Z'$ be independent with the normalized Dickman law
\[
  \E e^{zZ}=\exp\int_0^1(e^{zv}-1)\frac{\dd v}{v},\qquad
  m(g)=\E g(Z-Z').
\]
One construction of $Z$ is the sum of the points of a Poisson
process of intensity $\dd v/v$ on $(0,1]$. The sum converges
almost surely by its finite expectation. Its law charges
every open subinterval of $(0,\infty)$. Indeed one can prescribe
a finite number of points in a small interval away from zero,
exclude all other points above a sufficiently small cutoff,
and make the contribution from below the cutoff small with
positive probability. In particular $m(g)>0$ for $g$ as in
the first example.

Let $W$ be circular complex Gaussian white noise with control
measure $\dd v/v$ on $(0,\infty)$. Thus the real and imaginary
parts are independent real white noises of half this intensity.
For $\Real z=1$ define
\begin{align}
  a_z(v)&=(1-e^{zv})\ind_{v\le1},&
  b_z(v)&=e^{-zv}-\ind_{v\le1},\label{eq:ab}\\
  G_j(z)&=\int_0^\infty\!
   \left(a_z(v)e^{ijv}\dd W(v)+
         b_z(v)e^{-ijv}\dd\ov W(v)\right),\label{eq:G}\\
  \cY_j(g)&=\int_{\R}\wh g(1+it)\exp G_j(1+it)
                              \frac{\dd t}{2\pi}.\label{eq:process}
\end{align}
Here the stochastic integral in \eqref{eq:G} is over both
terms. Each coefficient is square integrable for the control
measure. The last integral exists in every fixed $L^r$, since
$\Var(\Real G_j(z))$ is bounded independently of $j$ and
$\Imag z$. Indeed $|a_z+\ov{b_z}|$ is $O(v)$ below 1 and
$e^{-v}$ above 1. Rotating $\dd W$ by $e^{ihv}$ preserves its
law. Thus $(\cY_j(g))_{j\in\Z}$ is stationary.

\begin{thm}\label{thm:field}
Under \eqref{eq:family}--\eqref{eq:size}, the variables
$Y_j(g)$ for any finite list of fixed integers $j$ and fixed
smooth compactly supported tests $g$ converge jointly in law
to \eqref{eq:process}. The first and second moments also
converge. In particular, with $\gamma$ Euler's constant,
\begin{align}
 \E\cY_j(g)&=m(g),&
 \E\cY_j(g)^2&=M(g),\label{eq:two}\\
 \E\cY_j(g)\ov{\cY_j(f)}
     &=e^{-\gamma}\int_{\R}g(v)\ov{f(v)}
                         \Prob(Z\ge v)\dd v.\label{eq:tail}
\end{align}
The limits in \eqref{eq:two}--\eqref{eq:tail} for the first
and second moments at one frequency are uniform for
$|j|\le S^2$.
\end{thm}

In particular the density for $\EX|D_j|^2$ is constant below
the conductor on the scale $t_m$. Above it the density is
multiplied by a Dickman tail. The second moment without
conjugation in \eqref{eq:two} depends on two variables, even
in a window wholly below the conductor.

\begin{thm}\label{thm:clt}
Suppose $g$ is real, nonnegative and not identically zero.
Let $N\to\infty$ with $N\le S^{2-\delta}$ for a fixed
$0<\delta<2$. Put
\begin{equation}\label{eq:I}
          I_N=\frac1{Nm(g)}\sum_{j=1}^N\ov{C_n(ij)}\Psi_jD_j .
\end{equation}
Then $\sqrt N(\ov{w_n}I_N-1)$ converges in law to a centered
Gaussian vector in $\R^2$, with convergence of the covariance
matrix. The limiting matrix, given in
Section~\ref{sec:normal}, is positive definite. In particular
\begin{equation}\label{eq:recover}
  \lim_X N\EX|I_N-w_n|^2\in(0,\infty),\qquad
  \EX|U_n I_N^2-\lambda(n^2+1)|\ll N^{-1/2}.
\end{equation}
The conclusions persist without $C_n(ij)$ if $N=o(S^{2/3})$.
\end{thm}

The tests in Theorem~\ref{thm:clt} may be supported in any
prescribed nonempty open interval. The result uses the
\emph{square of the average}. Theorem~\ref{thm:bessel}
uses the \emph{average of the squares}. It is the latter
operation that needs $M(g)\ne0$ to recover the sign.

\section{Comparison and strategy}\label{sec:history}

\subsect{Signs of quadratic values}
The question behind \eqref{eq:example} is whether
$\sum_{n\le X}\lambda(n^2+1)=o(X)$. For sign changes on
quadratics see Borwein, Choi and Ganguli~\cite{BCG}. The
probability-one theorem of Browning, Sofos and
Ter\"av\"ainen~\cite{BST} concerns varying polynomials.
In earlier work we examined the signs on sets selected by
divisors~\cite{Roots,Ends} and rewrote the unrestricted sum
using three factors of the quadratic value~\cite{Bands}.
The averaging over horizontal lines in~\cite{Lines} allows
the imaginary part of $n+i$ to vary. Here it is fixed at 1.
Here the summation variables in \eqref{eq:observation} can
all be taken coprime to $n^2+1$ when $D=1$, since the terms
at nonunits vanish. Section~\ref{sec:sign} specifies which
arithmetic average is still needed.

\subsect{Quartic sums}
For the arithmetic of quartic Gauss sums see
Ireland and Rosen~\cite[Chapter~9]{IR} and David, Dunn,
Hamieh and Lin~\cite[Section~3]{DDHL}. In the Gaussian
normalization Farland~\cite{FarlandSign} gives the square
of a normalized quartic Gauss sum on squarefree primary
moduli, including inert factors, and relates an angular
twist to a Liouville twist. See also his passage to
Dirichlet Gauss sums at primes of degree one
in~\cite{FarlandPinned}. We use the square identity in a
rational Dirichlet normalization. We include the calculation
because both the orientation and the parity factor in
\eqref{eq:root} affect the observable in
\eqref{eq:example}.

The primitive characters with primitive square are
classified in Gao and Zhao~\cite[Lemma~2.2]{GZcentral}.
This is the ambient family for \eqref{eq:family}.
Hong~\cite[Lemma~2.1]{HongQuartic} relates the rational
root number to the Gaussian sum with additive character
$e^{2\pi i\Imag(x/c)}$. His Theorem~1.1 evaluates a
smoothed first moment of central $L$-values over the
ambient family under generalized Riemann hypotheses.
Here we use the rational sums directly. In particular
the sign calculation will not require a mean value
theorem over the ambient family.

\subsect{Character sums at the conductor}
Gao and Zhao~\cite{GZlarge} prove large sieve estimates over
quartic characters. In~\cite[Theorem~1.1]{GZmean} they
estimate unweighted cubic and quartic character sums averaged
over a family indexed by products of prime powers. Their
shifted moment bounds in~\cite[Theorem~1.3]{GZshift} give,
under GRH, upper bounds for high absolute moments of smooth
character sums. Our family consists of characters from
one line in the Gaussian integers. Even the elementary
estimate of Lemma~\ref{lem:line} benefits from working on
that line. It uses complete sums in the parameter $n$.
The stronger saving needed on certain subsets of the
coefficients comes from their support.

For a large prime modulus, Hussain~\cite[Theorem~1.1]{Hussain}
obtains a limiting random Fourier series for character
paths as the character varies. Harper~\cite{HarperMoving} studies
short moving intervals for a fixed character. In~\cite{Carriers}
we sampled characters at fixed prime modulus with probabilities
proportional to a squared sum. Our characters
have fixed order, their conductors vary with a polynomial
value, and we omit all multiples of the primes up to $y$.
The observation window is on the scale of $\log y$ in the
logarithm of the argument. In particular, even a fixed test
in this scale can have support on both sides of the
conductor. A Dickman tail also occurs in the variance of
sifted integers in short intervals, as shown by
Gorodetsky~\cite{GoroSift}. The second moment
\eqref{eq:tail} comes from an Euler product on the dual
side of a functional equation.

The connection between random multiplicative functions and
random Euler products is central, for example, in the limit
theorem of Gorodetsky and Wong~\cite{GoroWong}. A related covariance
calculation for phases at nearby heights occurs in the
model for zeta studied by Arguin, Belius and
Harper~\cite{ABH}. In \eqref{eq:window} the logarithmic
growth of the variance of a difference of phases determines
which powers of the Euler product survive averaging.

\subsect{The two lengths}
Write $m=b\ell$ when applying inclusion and exclusion over
$p\le y$. A dual sum for $\ell$ has length close to $b$ in
logarithmic scale. For a useful illustration, replace the
cutoff in \eqref{eq:observation} by $1-\ind_{p\mid m}$ at a
single prime. The two dual sums have coefficients proportional
to $1$ and $-\chi_n(p)/\sqrt p$, with their smooth weights
translated relative to one another by $u_p$. Multiplying
these differences over all the small primes gives the
numerator of a product. The reciprocal Euler factors come
from the dual sum. At a small prime their linear terms have
opposite real parts to first order in $u_p$. Removing the
phase as well gives two small complex coefficients,
$a_z(u_p)$ and $b_z(u_p)$ in \eqref{eq:ab}.

The difficulty with this calculation is that $\prod_{p\le y}p$
can exceed any fixed power of $X$. Section~\ref{sec:sieve}
estimates the error from $b>X^\sigma$ in mean square, for
arbitrarily small fixed $\sigma>0$. For smaller dyadic blocks
of the error we average the dual sum. For larger ones we
average a factor of $b$ and use Burgess on the dual sum.
This gives an unconditional estimate in the range
\eqref{eq:size}. Related questions of sieve approximation for
counts in progressions and short intervals were considered
in~\cite{Sifting}. We give all estimates needed here.

\subsect{From one frequency to many}
Sections~\ref{sec:euler} and~\ref{sec:transfer} justify the
Euler product calculation by short polynomials.
Sections~\ref{sec:contractions} and~\ref{sec:process} identify
the Gaussian integrals. Estimating every covariance by its
absolute value at this point could lose a logarithm. We
separate the component linear in the Gaussian noise, in the
spirit of the distinction by Hermite rank in the work of
Breuer and Major~\cite{BreuerMajor}. Its spectral density is bounded.
All higher components together have summable covariance.
This gives \eqref{eq:bessel} at power 2 in
Section~\ref{sec:square}. The other powers need a different
calculation, in Section~\ref{sec:phase}.

For the central limit theorem the number of frequencies
grows with $X$. We work with connected contributions before
taking the Gaussian limit. For background on connected
diagrams, cumulants and bounds by spanning trees see
Leonov and Shiryaev~\cite{LS}, Peccati and Taqqu~\cite{PT}
and F\'eray~\cite{Feray}. Here interactions involving three
or more frequencies have a saving depending on their
cardinality. This will allow us to retain them in
Section~\ref{sec:normal} until the sum over frequencies.

\section{Characters on a line of Gaussian integers}\label{sec:local}

An odd Gaussian integer is primary when it is congruent to
1 modulo $(1+i)^3$. Each odd ideal has a unique primary
generator. For a Gaussian prime $\pi$ of odd norm $\mathcal N\pi$
we use the fourth root of unity congruent to
$x^{(\mathcal N\pi-1)/4}\bmod\pi$ for $\pcs{x}{\pi}$,
with value zero at multiples of $\pi$. Extend by multiplication
in the denominator, independently of its unit.

An odd prime dividing $n^2+1$ splits and precisely one of its
two Gaussian primes divides $n+i$. The valuation of $1+i$ in
$n+i$ is either zero or one. Consequently a divisor of norm
$D$ exists and is unique up to a unit. The choices over odd
primes are determined by $n\bmod D$. Adjustment by a unit to
make the quotient primary is fixed on the chosen progression,
since a change divisible by $16D$, divided by a fixed
divisor of norm $D$, is divisible by 16 in $\Z[i]$.

\subsect{The sign}
The factors of $c_n$ are primary primes, one of norm $p$ for
each $p\mid q$. Thus $\chi_n$ is a product of primitive
quartic characters of distinct prime moduli. Its square is
the Jacobi symbol modulo $q$, and $\chi_n(-1)=(-1)^{(q-1)/4}$
is constant. We recall the calculation of the phase. Write
$\psi=(\cdot/\pi)_4$ at a prime of norm $p$, $\eta=\psi^2$,
and $J(\psi,\xi)=\sum_{x\bmod p}\psi(x)\xi(1-x)$.
The number of solutions of $4x(1-x)=t$ is $1+\eta(1-t)$, so
\[
   J(\psi,\psi)=\ov{\psi(4)}J(\psi,\eta),
             \qquad \ov{\psi(4)}=(2/p)=\psi(-1).
\]
The norm of $J(\psi,\eta)$ is $p$ by the Gauss--Jacobi
identity. Reduction modulo $\pi$ gives the sum of the
polynomial $x^{(p-1)/4}(1-x)^{(p-1)/2}$ of degree less than
$p-1$ over the field, hence zero. Also
\[
 J(\psi,\eta)=-1-2\sum_{\eta(1-x)=-1}\psi(x)
                       \equiv -1\pmod{(1+i)^3}.
\]
Indeed the last sum has an even number $(p-1)/2$ of terms,
all congruent to 1 modulo $1+i$. Therefore $J(\psi,\eta)=-\pi$.
Jacobi sums multiply by the Chinese remainder theorem. The
quadratic Gauss sum for the Jacobi symbol is $\sqrt q$ since
$q\equiv1\bmod4$ is squarefree. With $\tau(\chi)$ denoting
the unnormalized Gauss sum in \eqref{eq:root}, we get
\[
 \tau(\chi_n)^2=J(\chi_n,\chi_n)\tau(\chi_n^2)
      =\mu(q)\chi_n(-1)c_n\sqrt q,\qquad
 w_n^2=\mu(q)c_n/|c_n|.
\]
This proves \eqref{eq:sign}. The elementary Gauss sum
identities used here may be found in~\cite{IR,IK}.

\subsect{The individual primes}
Write $\mathcal B=\{p:p\mid 2D\}$. For odd $p$ use
$\epsilon_p=(-1)^{(p-1)/2}$ so that $\epsilon_p p$ is
primary. Its norm $p^2$ is $1\bmod8$. Quartic reciprocity
therefore gives
\begin{equation}\label{eq:reciprocity}
    \chi_n(p)=\chi_n(\epsilon_p)\pcs{c_n}{p}.
\end{equation}
This holds also in the nonunit case, by zero extension.
For $p\in\mathcal B$ odd, $c_n\bmod p$ is fixed. At 2,
$c_n\bmod16$ determines the value by the supplementary
laws for $i$ and $1+i$, since $2=-i(1+i)^2$.
See~\cite[Section~3]{DDHL} and~\cite[(2.5)]{GZfirst}.

For $p\notin\mathcal B$, \eqref{eq:reciprocity} gives a
function $x_p(n)$ defined on the entire progression by
extending the fixed factors as constants. It is a fixed
unit multiple of
\[
             \xi(n+i),\qquad \xi(x)=\pcs{x}{p}.
\]
Here $\xi$ is a character on $\mathbb F_p[T]/(T^2+1)$ with
$T$ representing $i$. It has order four on the units and is
trivial on $\mathbb F_p^*$. At a split prime the two
components on constants are conjugates. At an inert prime
the assertion follows from $4\mid p+1$. The nonunits give
zero. At the places of $\mathcal B$ take $x_p$ constant as
above. Extend $x_m$ completely multiplicatively.

\begin{lem}\label{lem:local}
If $p\notin\mathcal B$, $4\nmid a$ and $a>0$, then
\[
  \left|\sum_{n\bmod p}x_p(n)^a\right|=1,\qquad
  \max_b\left|\sum_{n\bmod p}x_p(n)^a e^{2\pi i bn/p}\right|
                                      \le 3\sqrt p+1.
\]
\end{lem}
\begin{proof}
Sum $\xi^a$ over all residues modulo $T^2+1$. The monic
linear polynomials, with their nonzero scalar multiples,
account for all residues except constants. The total is
zero and the constants contribute $p-1$. This gives the
first assertion.

For $n\ne0$, the monic polynomial $F=T-1/n$ satisfies
$F'(0)/F(0)=-n$. Also $n+T=T(1-nT)$ modulo $T^2+1$.
Apply the Riemann hypothesis for Dirichlet characters over
$\mathbb F_p[T]$ to the character of modulus $T^2(T^2+1)$
defined on units by
\[
   F\longmapsto
      \xi(F)^a\exp\left(-\frac{2\pi i b}p
                              \frac{F'(0)}{F(0)}\right).
\]
The logarithmic derivative is taken in $\mathbb F_p$ and
the argument of the additive character is read modulo $p$.
This character is nonprincipal by the component at $T^2+1$.
Its $L$-polynomial has degree at most three and inverse
roots of modulus at most $\sqrt p$, including possible
trivial factors~\cite{Rosen}. Its linear coefficient is
the desired sum for $n\ne0$ up to a constant unit, since
$F=T$ is a nonunit. Add back $n=0$.
\end{proof}
\subsect{Conditioning on squarefreeness}
For $p\notin\mathcal B$ take $\xi_p=x_p(t)$ with $t$ uniform
modulo $p^2$ subject to $p^2\nmid t^2+1$. Choose these
variables independently, and take $\xi_p=x_p$ at the fixed
places. Use $\xi_m$ for their completely multiplicative
extension. Only two classes at most are removed modulo $p^2$.
Lemma~\ref{lem:local} therefore gives
\begin{equation}\label{eq:bias}
 |\E\xi_p|+|\E\xi_p^2|\ll_D 1/p,\qquad
                   \E|\xi_p|^2=1+O_D(1/p).
\end{equation}
The same estimates hold for the unconditioned local variables
$\xi_p^0$, obtained using uniform $t\bmod p$.

For a monomial $J$ in the variables and their conjugates,
let its size be the product of the primes occurring in it,
counted with multiplicity in both orientations.

\begin{lem}\label{lem:mono}
On an admissible progression the number of integers in
\eqref{eq:family} is $\rho X+O_D(X^{11/12})$, with $\rho>0$.
Uniformly for monomials of size at most $X^{1/10}$ we have
\begin{equation}\label{eq:mono}
       \EX J(\chi_n)=\E J(\xi)+O_D(X^{-1/12}).
\end{equation}
\end{lem}
\begin{proof}
Insert $\sum_{l^2\mid n^2+1,\,(l,2D)=1}\mu(l)$ into the
sum of $J(x)$ over the whole progression. For
$l\le X^{1/10}$ the number of admissible residues modulo
$l^2$ is at most $2^{\omega(l)}$. With $m$ the size of $J$,
passing to a complete mean for this term costs at most
$O(2^{\omega(l)}m)$ by splitting into classes, including
when $(m,l)>1$. The sum of the complete means extends to
all $l$ with a tail of size $O(X^{-1/10+o(1)})$ in the
average. By the Chinese remainder theorem the resulting
main term in the sum is $\rho X\E J(\xi)$, where
\[
  \rho=\frac1{Q_D}\prod_{p\notin\mathcal B}
   \left(1-\frac{\#\{t\bmod p^2:t^2+1\equiv0\bmod p^2\}}{p^2}\right)>0.
\]
To bound the tail in the original sum, use $|J|\le1$ and
sum $2^{\omega(l)}(1+X/l^2)$ up to $X^{2/3}$ starting at
$X^{1/10}$. For larger $l$ group by
$B=(n^2+1)/l^2\ll X^{2/3}$. For fixed nonsquare $B$, two
solutions of $n^2-Bl^2=-1$ with $n,l>0$ give a quotient of
units $n+l\sqrt B$ in $\Z[\sqrt B]$. If ordered to exceed
1, this quotient is $a+b\sqrt B$ with $a,b$ positive
integers since its conjugate is its inverse. Thus the
values are multiplicatively separated and there are
$O(\log X)$ solutions. Square $B$ gives none. These errors
are $O_D(X^{11/12})$. Take $J=1$ first and then divide.
\end{proof}

\subsect{A mean square bound on the line}
We use $k\asymp K$ in sums below for a dyadic block of
positive integers, including a block for 1 when necessary.
Implicit constants may depend on the progression.

\begin{lem}\label{lem:line}
For $1\le K\le X^{B_0}$, $B_0$ fixed, and $|a_k|\le1$,
\begin{equation}\label{eq:dense}
 \left\|\sum_{k\asymp K}\frac{a_k\chi_n(k)}{\sqrt k}
    \right\|_{2,X}\ll_{\eps,B_0}X^\eps(1+K/\sqrt X).
\end{equation}
On a subset $\mathcal A$ of $M$ squarefree integers in the
block we have
\begin{equation}\label{eq:sparse}
 \left\|\sum_{k\in\mathcal A}\frac{a_k\chi_n(k)}{\sqrt k}
    \right\|_{2,X}
       \ll_{\eps,B_0} X^\eps\left(\sqrt{M/K}+M/\sqrt X\right).
\end{equation}
\end{lem}
\begin{proof}
Majorize by the second moment on the entire progression
using $x_k(n)$. This costs a bounded factor. For each pair
$k,l$ the monomial $x_k\ov{x_l}$ has a period given by
the product of the primes outside $\mathcal B$ dividing $kl$.
At such a prime, if the exponents differ modulo 4 use
Lemma~\ref{lem:local}. Otherwise the trivial Fourier bound
$p$ suffices since $p^2\mid kl$. The change of variable
from the progression is invertible at these primes.
Consequently all unnormalized Fourier coefficients over
this period are $\ll_\eps X^\eps\sqrt{kl}$ by the Chinese
remainder theorem, using $C^{\omega(kl)}\ll_\eps X^\eps$
with an adjustment of $\eps$. Completion of the interval
using the geometric sum bound gives an error in the
average of $O_\eps(X^{-1+\eps}\sqrt{kl})$ from the
nonconstant coefficients.

Write $b(k,l)=|\E\xi_k^0\ov{\xi_l^0}|$ for the modulus of
the complete mean. For \eqref{eq:dense} use
$\sum_{k,l}b(k,l)(kl)^{-1/2-\eps}<\infty$ by its Euler
product. The first degree gains $1/p$ by
\eqref{eq:bias}, and degrees at least two give
$O_\eps(p^{-1-2\eps})$. For squarefree $k,l$,
Lemma~\ref{lem:local} gives $b(k,l)\ll_D (k,l)^2/(kl)$.
The sum of this bound over $l$ at fixed $k$ is
$\ll_D\sum_{u\mid k}u^{-1}\sum_{v\le 2K}v^{-1}\ll_\eps X^\eps$
by taking $u=k/(k,l)$ and $v=l/(k,l)$. Summing the
completion errors over the pairs gives the other term in
each bound.
\end{proof}

\section{Truncating the sieve at the conductor}\label{sec:sieve}

Write $P_y=\prod_{p\le y}p$ and $v_b=\log b/L$. Fix
$\psi\in C^\infty_c(\R)$ equal to 1 in a neighborhood of
zero. We will be free to make this neighborhood and the
support arbitrarily small, independently of $X$.

\begin{prop}\label{prop:sieve}
Under \eqref{eq:family}--\eqref{eq:size} there is an $\eta>0$
such that, uniformly for $|j|\le S^2$,
\begin{equation}\label{eq:sieve}
 \left\| D_j-
 \sum_{m\ge1}\frac{\chi_n(m)}{\sqrt m}g(t_m)e^{ij t_m}
       \sum_{b\mid(m,P_y)}\mu(b)\psi(v_b)\right\|_{2,X}\ll X^{-\eta}.
\end{equation}
The constants may depend on $D,c,g,\psi$.
\end{prop}

\begin{proof}
Choose
\begin{equation}\label{eq:parameters}
                 1-1/c<r<2/17,\qquad A=X^{17/21}.
\end{equation}
For $Z\ge1$ we have
\begin{equation}\label{eq:rankin}
 \#\{b\mid P_y:b\le Z\}\le Z^r\prod_{p\le y}(1+p^{-r})
             \ll_\eps Z^rX^\eps,
\end{equation}
since $y^{1-r}=o(L)$. By exact inclusion and exclusion, the
difference in \eqref{eq:sieve} uses
$\mu(b)(1-\psi(v_b))$ in place of $\mu(b)\psi(v_b)$.
Group $b$ into dyadic blocks $b\asymp Z$, where
$X^{\sigma_0}\ll Z\le X^{2+o(1)}$ for some fixed
$\sigma_0>0$ depending on the plateau of $\psi$.

\subsect{A factor of the sieve divisor}
For $t\in\R$ put
\[
  T_n(t)=\sum_{\substack{b\asymp Z\\ b\mid P_y}}
    \frac{\mu(b)(1-\psi(v_b))\chi_n(b)}{\sqrt b}(b/Z)^{it}.
\]
Direct summation gives $\|T(t)\|_\infty\ll_\eps X^\eps Z^{r-1/2}$.
For $Z\ge A$ we also have
\begin{equation}\label{eq:pref}
             \|T(t)\|_{2,X}\ll_\eps X^\eps Z^{r-1/2}A^{-r/2}.
\end{equation}
Indeed, take the blocks as $Z<b\le2Z$. List the prime
factors of $b$ in increasing order and multiply them up to
and including the first time the product reaches $A$.
Call this product $a$, so $A\le a\le Ay$. Write $b=af$.
At fixed $f$, the selection depends only on $a$, and the
outer character $\chi_n(f)$ has modulus at most 1.
There are at most $X^\eps A^r$ choices of $a$ up to an
implied constant by \eqref{eq:rankin}, absorbing $y^r$ by
using a smaller $\eps$. By \eqref{eq:sparse}, the norm of
the sum in $a$ with weight $1/\sqrt a$ is
\[
   \ll_\eps X^\eps(A^{(r-1)/2}+A^r/\sqrt X)
       \ll_\eps X^\eps A^{(r-1)/2},
\]
after dyadic subdivision, since $A^{1+r}\le X$.
The sum of $1/\sqrt f$ over the possible divisors
$Z/(Ay)<f\le 2Z/A$ of $P_y$ is
$\ll_\eps X^\eps (Z/A)^{r-1/2}$ by \eqref{eq:rankin}.
Multiplication proves \eqref{eq:pref}. We adjust arbitrary
positive $\eps$ at each use.

\subsect{The dual variable}
For $u>0$ put
$f_j(u)=u^{-1/2}g(\log u/S)e^{ij\log u/S}$ and extend by
zero to the rest of the line. In this paragraph use the
Fourier transform
$\mathcal F f(\xi)=\int f(u)e^{-2\pi i u\xi}\dd u$.
After $m=b\ell$ the sum in $\ell$, with the factor
$\chi_n(b)/\sqrt b$ kept outside, is exactly
\begin{equation}\label{eq:poisson}
 \sum_{\ell\ge1}\frac{\chi_n(\ell)}{\sqrt\ell}
                  g(t_{b\ell})e^{ij t_{b\ell}}
  =\frac{\tau(\chi_n)}{\sqrt q}\frac{X}{\sqrt{bq}}
          \sum_{k\ne0}\ov{\chi_n(k)}
                \mathcal F f_j\left(\frac{kX^2}{bq}\right).
\end{equation}
This is Poisson summation on the residue classes modulo $q$.
There is no zero frequency since the character is nonprincipal.
All fixed Schwartz seminorms of $f_j$ and of $\mathcal F f_j$
are bounded by powers of $L$, by \eqref{eq:size} and
$|j|\le S^2$.

Separate the signs of $k$, including the parity factor for
negative $k$. On $|k|\asymp K$ the multiplier left after
extracting $1/\sqrt{|k|}$ is
\[
     \frac{X\sqrt{|k|}}{\sqrt{bq}}\,
                    \mathcal F f_j\left(\frac{kX^2}{bq}\right).
\]
Use coordinates $\log(b/Z)$ and $\log(|k|/K)$. Multiply
by smooth compactly supported cutoffs equal to 1 on the two
blocks, and take Fourier inversion in these coordinates. For any
fixed $B_1,B_2>0$, the integral of the modulus of its
Fourier coefficients with weight $(1+|t|+|t'|)^{B_1}$ is
\begin{equation}\label{eq:multiplier}
         \ll L^{O_{B_1,B_2}(1)}
             \sqrt{K/Z}\,(1+K/Z)^{-B_2}.
\end{equation}
One may take the supremum over $q/X^2$ in its fixed compact
range inside the integral. Indeed, each fixed derivative
in the two coordinates has the same bound on a fixed
compact support, by rapid decrease and the chain rule.
Integration by parts gives \eqref{eq:multiplier}.
Thus we may estimate products of $T_n(t)$ with
\[
  B_n(t')=\sum_{k\asymp K}
             \frac{\ov{\chi_n(k)}}{\sqrt k}(k/K)^{it'}
\]
before integrating, allowing for the dependence of the
multipliers on $n$. Blocks $K>X^4$ are negligible to any
fixed power of $X^{-1}$ by \eqref{eq:multiplier}, taking
$B_2$ large and using the trivial bound for the sum.

\subsect{The meeting point of the two bounds}
By \eqref{eq:dense} and the Burgess bound with parameter
three~\cite{Burgess,IK},
\begin{align*}
 \|B(t')\|_{2,X}&\ll_\eps X^\eps(1+K/\sqrt X),\\
 \|B(t')\|_\infty&\ll_\eps
          (1+|t'|)X^{2/9+\eps}K^{1/6}.
\end{align*}
For the latter estimate apply partial summation to the
interval bound $K^{2/3}q^{1/9+\eps}$, since $q\asymp_D X^2$
is squarefree. For intervals longer than the conductor
one can first remove complete periods from partial sums.
By \eqref{eq:multiplier} we can replace $K$ by $Z$ in the
two estimates when summing over dyadic $K$, at a cost
$O_\eps(X^\eps)$.

For $Z\le A$ use the supremum norm of $T$ and the mean
square bound for $B$. For $Z\ge A$ use \eqref{eq:pref}
and the supremum norm of $B$. Up to a factor $O_\eps(X^\eps)$
the bounds for the $L^2$ norm of the block are respectively
\begin{equation}\label{eq:junction}
 \begin{cases}
    Z^{r-1/2}+Z^{r+1/2}/\sqrt X, & Z\le A,\\
    Z^{r-1/3}A^{-r/2}X^{2/9}, & Z\ge A .
 \end{cases}
\end{equation}
The first term saves a power since $Z\gg X^{\sigma_0}$.
The other two attain their maxima at $A$, with exponents
$(17r-2)/21$ and $(17r/2-1)/21$ in $X$. Both are negative
by \eqref{eq:parameters}. Sum over $O(L)$ blocks, taking
$\eps$ small enough. This proves \eqref{eq:sieve}.
\end{proof}

\section{An Euler product with bounded moments}\label{sec:euler}

The following calculation will be used twice. It bounds
the short polynomials needed to remove the gamma factors,
and identifies their law in the independent model. Keep the
variables $\xi_p$ from \eqref{eq:bias}. A phase such as
$\Psi_j(\xi)$ denotes \eqref{eq:observation} with $\chi_n$
replaced by $\xi$. With $z=1+it$, put
\begin{equation}\label{eq:F}
 F_{y,j}(z)=\Psi_j(\xi)
   \prod_{p\le y}\left(1-\frac{\xi_p e^{(z+ij)u_p}}{\sqrt p}\right)
   \prod_p \left(1-\frac{\ov{\xi_p}e^{-(z+ij)u_p}}{\sqrt p}\right)^{-1}.
\end{equation}
All infinite products are limits in increasing prime order.
We work with $X$ large enough that $S\ge12$.

To describe truncations, let $\sigma>0$ be fixed, take $\psi$
as in Proposition~\ref{prop:sieve} vanishing on
$[\sigma,\infty)$ and choose $\theta\in C_c^\infty(\R)$
equal to 1 on $[0,2\sigma]$, zero on $[3\sigma,\infty)$.
For a completely multiplicative $x$ with $|x_p|\le1$ let
\begin{equation}\label{eq:P}
 P_j(z;x)=
  \sum_{\substack{b\mid P_y\\ k\ge1}}
  \frac{\mu(b)x_b\ov{x_k}}{\sqrt{bk}}\,
   \psi(v_b)\theta(v_k)e^{(z+ij)(u_b-u_k)}.
\end{equation}
Write $H=L/S$, so that $u_b=Hv_b$.

\begin{lem}\label{lem:prod}
For every fixed $r\ge1$ the product \eqref{eq:F} exists
almost surely and in $L^r$, and uniformly in $t,j$ we have
\begin{equation}\label{eq:ptail}
 \|F_{y,j}(z)\|_r\ll_r1,\qquad
 \|\Psi_j(\xi)P_j(z;\xi)-F_{y,j}(z)\|_r\ll_{r,\psi,\theta}
                                                e^{-\eta H}
\end{equation}
for some $\eta>0$. Constants may depend on $D$ throughout.
\end{lem}

\begin{proof}
In the first product after $\Psi_j$ allow an extra factor
$e^{(\beta+ir_1)u_p}$ multiplying $\xi_p$, and in the second
allow $e^{(\nu+ir_2)u_p}$ multiplying $\ov{\xi_p}$, where
$0\le\beta,\nu\le1/2$. We claim an $L^r$ bound polynomial in
$T_0=1+|r_1|+|r_2|$ independent of $j,t$. Start with a
finite product over all primes up to some $P\ge y$.

For $p\le y$ the logarithms can be expanded since
$e^{3u_p/2}/\sqrt p\le p^{-3/8}$. In the logarithm of the
modulus of the product the phase drops out. For
$Z_p=\xi_p e^{i(t+j)u_p}$ the linear term is
\[
  \frac1{\sqrt p}\Real\left(
       -Z_p e^{(1+\beta+ir_1)u_p}
       +\ov{Z_p}e^{(-1+\nu+ir_2)u_p}\right).
\]
Its absolute value is $\ll\min(T_0u_p,1)/\sqrt p$, by
cancellation of the real parts at $u_p=0$ with $Z_p$ held
fixed. Its expectation is $O_D(p^{-3/2})$. The degree two
terms have expectation $O_D(p^{-2})$ by \eqref{eq:bias},
and the sum of degrees at least three is $O(p^{-3/2})$
absolutely, since $u_p\le1$. Above $y$ the linear term
is bounded by $e^{-u_p/2}/\sqrt p$, and the same bounds
on expectations and higher degrees apply.
The prime number theorem or partial summation using the
Chebyshev bound gives
\begin{equation}\label{eq:small}
 \sum_{p\le y}\frac{\min(T_0u_p,1)}p\ll\log(2T_0),\qquad
               \sum_{p>y}\frac{e^{-u_p}}p\ll1.
\end{equation}
In the first sum split at $y^{1/T_0}$. These bounds control
the sum of the variances. Taking the exponential moment at
$r$ now costs $\exp(O_r(\log(2T_0)))$ by independence
and Taylor's formula for each bounded real logarithm.
The logarithms of the infinite tail also converge as complex
variables almost surely by summability of their means and
variances. Uniform bounds at higher orders give $L^r$
convergence. This proves the claim and the first estimate
in \eqref{eq:ptail}.

For the second estimate, expand the finite product before
passing to its limit. Its two indices are $b,k$ as in
\eqref{eq:P}, with the restriction on the prime factors
of $k$ coming from $P$. Split the difference multiplier as
\[
     1-\psi(v_b)\theta(v_k)
              =(1-\psi(v_b))+\psi(v_b)(1-\theta(v_k)).
\]
For the first summand use $\beta=1/2$ above and take Fourier
inversion in $u_b$ of the function
\[
       \ind_{u\ge0}(1-\psi(u/H))e^{-u/2}.
\]
It is smooth. Its Fourier transform has $L^1$ norm
$O(e^{-\eta H})$ with any fixed polynomial weight, since
the same estimate holds for every fixed derivative of the
function in $L^1$. For the second summand use $\nu=1/2$
and the corresponding function with $\theta$ in $u_k$,
as well as $\psi(u_b/H)$ whose Fourier transform has
bounded weighted $L^1$ norm by scaling. The shifts in the
claim are precisely the two Fourier variables. Minkowski's
inequality proves the bound, uniformly in $P$. On taking
$P\to\infty$ the truncated sum stabilizes since $k\le X^{3\sigma}$.
\end{proof}

\subsect{Real powers of short phases}
We will use products of a bounded number of phases and
subproducts as in Theorem~\ref{thm:window}, with real powers
in a fixed compact set. Each factor of the form
\[
      \prod_{p\in\mathcal P}
            (1-\zeta_p x_p/\sqrt p)^{a},
      \qquad \mathcal P\subseteq\{p\le y\},\quad |\zeta_p|=1,
\]
or its conjugate, may be expanded and cut at index
$X^\sigma$ with uniform absolute error $O(X^{-\eta})$.
Indeed choose $0<\nu_0<1/2$ with $c(1/2+\nu_0)<1$.
If $b_m$ are its expansion coefficients including
$m^{-1/2}$, then
\begin{equation}\label{eq:phasecut}
 \sum_m |b_m|m^{\nu_0}
 \le\prod_{p\le y}(1-p^{-1/2+\nu_0})^{-\lceil|a|\rceil}
 \le\exp(O_a(y^{1/2+\nu_0}))=X^{o(1)} .
\end{equation}
The first inequality follows from the binomial series by
taking absolute values term by term. The estimate persists
for the product of the approximations, since the total
number of factors is fixed.

\section{The reduction to short polynomials}\label{sec:transfer}

Let
\[
  \cY_{y,j}(g)=\dint\wh g(1+it)F_{y,j}(1+it)\frac{\dd t}{2\pi}.
\]
It is useful to distinguish $\cY_{y,j}$ from the Gaussian
functional $\cY_j$ in \eqref{eq:process}. The first one
retains the discrete primes and the local measures of
Section~\ref{sec:local}.

\begin{prop}\label{prop:reduction}
Fix an integer $r\ge2$ and a bound on the number and powers of
the phases in \eqref{eq:phasecut}. For sufficiently small fixed
$\sigma>0$ there is a polynomial $Q_j(x)$ such that
\begin{align}
 &\|D_j\|_{2,X}\ll_g1,\qquad
 \|Y_j-Q_j(\chi_n)\|_{2,X}\ll_g\frac{\log(2S)}S,\label{eq:l2}\\
 &\|Q_j(\xi)-\cY_{y,j}\|_r\ll_{g,r} e^{-\eta H} \label{eq:lmodel}
\end{align}
for some $\eta>0$. The estimates are uniform for $|j|\le S^2$.
In products of at most $r$ such polynomials and their
conjugates, also multiplied by the allowed phases, arithmetic
expectations can be replaced by expectations in the independent
model with error $O(X^{-\eta})$. Different factors can have
different $j$ and different fixed tests. Implied constants
may also depend on the fixed parameters and cutoffs.
\end{prop}

\begin{proof}
From \eqref{eq:P}, $P_j$ has monomial sizes at most
$X^{4\sigma}$ and sum of absolute coefficients at most
$X^{2\sigma+o(1)}$, uniformly on $\Real z=1$. Here we use
$b^{1/S}\le X^{\sigma/S}$. By \eqref{eq:mono} all its
moments up to any prescribed even order transfer with a
power saving if $\sigma$ is sufficiently small. In
particular Lemma~\ref{lem:prod} shows that
\begin{equation}\label{eq:pnorm}
                    \|P_j(1+it;\chi_n)\|_{2,X}\ll1 .
\end{equation}
This preliminary estimate does not use a functional equation.

\subsect{Applying the functional equation}
Use Proposition~\ref{prop:sieve} and put $m=b\ell$ in its
short divisor sum. Mellin inversion starts on $\Real z=-S$,
where the sum in $\ell$ gives
$L(1/2-(z+ij)/S,\chi_n)$. The other factors in the
integrand, apart from $\wh g(z)$, are
\[
        X^{-2(z+ij)/S}
           \sum_{b\mid P_y}\frac{\mu(b)\chi_n(b)}{\sqrt b}
                          \psi(v_b)e^{(z+ij)u_b}.
\]
Move to $\Real z=S$. The $L$-function is entire and of
polynomial growth in this strip at fixed $X$, and $\wh g$
decreases rapidly there. Apply the functional equation for
the primitive character~\cite{IK}. The power of $X$ times
the $L$-function becomes
\[
       w_n C_n(z+ij)
            L(1/2+(z+ij)/S,\ov{\chi_n}).
\]
The dual series in $k$ now converges absolutely.

Insert $\theta(v_k)$ with a negligible error. In the
difference $b\le X^\sigma$, $k\ge X^{2\sigma}$. In each
term move the line farther to $\Real z=AS$ with large fixed
$A>1$. The gamma ratio is holomorphic throughout this move.
It is bounded on the last line by
$O_{A,D}((1+(|j|+|\Imag z|)/S)^A)$ by Stirling's formula.
The integral of $|\wh g(AS+it)|$ against any fixed
polynomial weight in $|t|$ is $X^{o(1)}$, by integration
by parts and $S=O(\log L)$. Thus the total error is bounded by
\[
 X^{o(1)}\sum_{b\le X^\sigma} b^{A-1/2}
          \sum_{k\ge X^{2\sigma}} k^{-A-1/2}
       \ll X^{\sigma(3/2-A)+o(1)}.
\]
We can take $A$ arbitrarily large. For the finite sum left
over, return to $\Real z=1$. Up to a power saving in
$L^2$ this gives
\begin{equation}\label{eq:reduced}
 Y_j=\Psi_j\dint \wh g(1+it)
     \frac{C_n(1+i(t+j))}{C_n(ij)}P_j(1+it;\chi_n)
                                         \frac{\dd t}{2\pi}.
\end{equation}
For $0\le\Real z\le1$ the gamma arguments are in fixed
right half-planes for large $S$. On the segment from
$ij$ to $1+i(t+j)$, Stirling bounds $C_n$ by
$O_D((1+(|j|+|t|)/S)^{1/S})$ and its logarithmic derivative
by $O_D(S^{-1}\log(2+(|j|+|t|)/S))$. Hence the ratio in
\eqref{eq:reduced} differs from 1 by
$O_D((1+|t|)^3\log(2S)/S)$. Use \eqref{eq:pnorm} before
integrating to remove this error in $L^2$. This also proves
the bound for $D_j$ since $|Y_j|=|D_j|$.

\subsect{The polynomial}
Let $\Psi_j^{\rm cut}$ denote the approximation to $\Psi_j$
obtained by cutting the two factors in \eqref{eq:phasecut}.
Take
\begin{equation}\label{eq:Q}
 Q_j(x)=\Psi_j^{\rm cut}(x)
     \sum_{b\mid P_y,\ k\ge1}\frac{\mu(b)x_b\ov{x_k}}{\sqrt{bk}}
       \psi(v_b)\theta(v_k)g(u_b-u_k)e^{ij(u_b-u_k)}.
\end{equation}
This is precisely the integral with ratio 1 and cut phase,
by inversion. Equations~\eqref{eq:pnorm} and
\eqref{eq:phasecut} justify the replacement in \eqref{eq:l2}.
In the independent model use \eqref{eq:ptail}, with the
same approximation for the phase, to obtain
\eqref{eq:lmodel}.

Finally, $Q_j$ has monomial sizes at most $X^{6\sigma}$
and coefficient mass $\ll X^{2\sigma+o(1)}$. If the additional
phases use $b_0$ binomial factors in total, take
$(6r+b_0)\sigma<1/40$. After \eqref{eq:phasecut}, the
product has monomial sizes at most $X^{1/40}$ and coefficient
mass at most $X^{1/40}$ for $X$ large. Lemma~\ref{lem:mono}
applies with a power saving. To return to the exact additional
phases, use H\"older and bounded $r$-th norms of $Q_j$ on
both sides. These follow from \eqref{eq:lmodel} and
\eqref{eq:mono} at the next even order, decreasing $\sigma$
if necessary.
\end{proof}

All subsequent moment comparisons at a fixed order use
$\sigma$ chosen for that order. In particular
\eqref{eq:l2} does not assert an approximation in every
$L^r$ for the original long sum. When we square $Y_j$,
Cauchy's inequality gives
\begin{equation}\label{eq:l1}
          \|Y_j^2-Q_j(\chi_n)^2\|_{1,X}\ll_g\log(2S)/S .
\end{equation}

\section{Joint moments before taking the limit}\label{sec:contractions}

For each of $r$ labels choose a frequency $|j_i|\le S^2$,
a point $z_i=1+it_i$ and a choice of conjugation. Write
$F_i,G_i,m_i$ for
\[
             F_{y,j_i}(z_i),\qquad G_{j_i}(z_i),\qquad
             \exp K(z_i)
\]
with this conjugation applied. Thus $m_i=\E\exp G_i$, since
$\int_0^\infty a_z(v)b_z(v)\dd v/v=K(z)$. Put
\[
       \Gamma_{il}=\E G_iG_l,\qquad
       T=2+\max_i |t_i|,\qquad \Delta_S=(1+\log S)^8/S^2 .
\]
For example, without conjugation,
\begin{equation}\label{eq:cross}
 \Gamma_{il}=\int_0^\infty
 \left(a_{z_i}b_{z_l} e^{i(j_i-j_l)v}
          +b_{z_i}a_{z_l}e^{-i(j_i-j_l)v}\right)\frac{\dd v}{v}.
\end{equation}
Conjugation of the $l$-th variable replaces the two
coefficients $(a_{z_l},b_{z_l})$ by
$(\ov{b_{z_l}},\ov{a_{z_l}})$ in this formula.
In particular, conjugation still gives a difference of
frequencies.

\begin{lem}\label{lem:joint}
Fix $r$. There is an $\eps_r>0$ such that if $T\le S^{\eps_r}$,
then for every $I\subseteq\{1,\ldots,r\}$,
\begin{equation}\label{eq:joint}
 \E\prod_{i\in I}F_i
      =\prod_{i\in I}c_i
        \prod_{\substack{J\subseteq I\\ |J|\ge2}}(1+H_J),
        \qquad c_i=\E F_i .
\end{equation}
The factors for $J$ depend only on the indicated labels.
With constants allowed to depend on $r,D$, we have
\begin{align}
 c_i&=m_i+O(T^C/S),\label{eq:single}\\
 H_{\{i,l\}}&=\exp(\Gamma_{il})-1+
                                O(T^C\Delta_S),\label{eq:pair}\\
 H_J&\ll T^C S^{-|J|}\qquad(|J|\ge3),\label{eq:hyper}\\
 |\Gamma_{il}|+|\exp(\Gamma_{il})-1|
                 &\ll \frac{T^C}{1+|j_i-j_l|} .\label{eq:decay}
\end{align}
In particular the bound in \eqref{eq:decay} also holds for
$H_{\{i,l\}}$ when $|j_i|,|j_l|\le S^{2-\delta}$ with fixed
$\delta>0$.
\end{lem}

\begin{proof}
\subsect{Local logarithms}
Let $\ell_{i,p}$ be the logarithm of the full $p$-factor
of $F_i$, including the phase, using the power series
convention. Put $v=u_p$. Before the chosen conjugation,
its first degree is
\begin{equation}\label{eq:degree}
       \frac1{\sqrt p}
       \left(a_{z_i}(v)e^{ij_i v}\xi_p+
                   b_{z_i}(v)e^{-ij_i v}\ov{\xi_p}\right).
\end{equation}
If $d_p=v$ for $v\le1$ and $d_p=e^{-v}$ otherwise, then
\begin{equation}\label{eq:logsmall}
  |\ell_{i,p}|\ll T d_p/\sqrt p,\qquad
  |\ell_{i,p}-(\text{first degree})|\ll T d_p/p .
\end{equation}
For $v\le1$ subtract the phase term degree by degree.
The differences involve $1-e^{kz_i v}$ or $e^{-kz_i v}-1$
divided by $k$, of size at most $O(T v e^{kv})$.
Sum the geometric tail, using $e^v/\sqrt p\le2^{-3/8}$ and
$e^v\le e$. Above 1 only the last factor in \eqref{eq:F}
remains. Thus the same argument gives \eqref{eq:logsmall},
and the tail of degrees at least three is $\ll T d_p/p^{3/2}$.
In particular,
\begin{equation}\label{eq:logsum}
 \sum_p|\E\ell_{i,p}|\ll T/S,\qquad
 \max_p d_p/\sqrt p\ll 1/S,\qquad
 \sum_p(d_p/\sqrt p)^m\ll_m S^{-m}\quad(m\ge3).
\end{equation}
The first estimate uses \eqref{eq:bias} for degrees one and
two, and the others follow from $d_p\le(\log p)/S$.

\subsect{The factors indexed by sets}
At each prime expand around the origin the analytic function
\[
         \log\E\exp\left(\sum_i s_i\ell_{i,p}\right).
\]
On a polydisk $|s_i|\le c_r\sqrt p/(T d_p)$ the expectation
differs from 1 by at most $1/2$ for a sufficiently small
$c_r>0$, by \eqref{eq:logsmall}. Thus the series can be
evaluated for $s_i=\ind_{i\in I}$ once $S$ is large and
$T\le S^{\eps_r}$, with $\eps_r<1$. Group its monomials by
the set $J$ of indices appearing. Cauchy's estimate and
\eqref{eq:logsum} give a bound $O_r(T^m/S^m)$ after
summing over primes for the terms of total degree at least
$m$ for each fixed $m\ge3$. The degree one and two terms
also sum absolutely for fixed $S$. Exponentiating each
group, summed over primes, gives $c_i$ for singletons
and $1+H_J$ for other sets. This proves \eqref{eq:joint}
and \eqref{eq:hyper}, including for repeated frequencies.

\subsect{Second degree}
The term in $s_i s_l$, $i\ne l$, is the covariance without
conjugation of the two logarithms, the specified conjugations
having already been made. On the diagonal the coefficient
of $s_i^2$ is half this expression with $l=i$.
Using \eqref{eq:degree} in place of each logarithm costs
$O(T^2/S^2)$ in the sum over primes, since
$\sum d_p^2/p^{3/2}\ll S^{-2}$. Replacing the local
covariances of $\xi_p,\ov{\xi_p}$ by those of a uniform
phase costs $O_D(T^2/S^2)$ by \eqref{eq:bias}. The
resulting sum is the prime version of \eqref{eq:cross},
with $\dd v/v$ replaced by $\sum_p p^{-1}\delta_{u_p}$.

We record the error in this last comparison. The part
$\log p\le(\log S)^4$ is $O(T^2\Delta_S)$ in both the
sum and the integral by the bound $O(T^2v^2)$ on the
coefficient product. Above this point use
\[
 \pi(x)=\operatorname{Li}(x)+O(xe^{-c_0\sqrt{\log x}})
\]
with some $c_0>0$, and partial summation on the two
sides of $v=1$. The functions of $\log p$ being summed
against $1/p$ are bounded, piecewise differentiable
with derivatives of polynomial size in $S,T$ and a
bounded jump at $S$. The error is smaller than every
fixed negative power of $S$, since
$\exp(-c_0(\log S)^2)$ absorbs these losses. This proves
an error $O(T^2\Delta_S)$ in the comparison. The same
argument applies to the diagonal with the factor $1/2$.

Finally each squared coefficient norm for $\dd v/v$ is
$O(\log(2T))$ by the bound $O(\min(Tv,1))$ below 1.
Thus $|\Gamma_{il}|\ll\log(2T)$. In \eqref{eq:cross} the
amplitudes including $1/v$ are $O(T^2v)$ near zero and
have total variation $O(T^C)$ on the two intervals, as
is seen by differentiation. Integrate by parts for
$j_i\ne j_l$. This proves \eqref{eq:decay}, since
$|e^u-1|\le |u|e^{|u|}$. Exponentiating the logarithmic
estimates gives \eqref{eq:single} and \eqref{eq:pair},
decreasing $\eps_r$ if needed.
\end{proof}

\subsect{Integrating the estimates}
In what follows, any fixed number of factors may be integrated
against the corresponding $\wh g(1+it)\dd t/(2\pi)$ or
its conjugate. Every fixed power of $T$ is integrable
against these weights in absolute value. Terms from
$T>S^{\eps_r}$ in the original product moments are
$O_A(S^{-A})$ for all fixed $A$, by Lemma~\ref{lem:prod}
and H\"older. The same holds for moments of the Gaussian
exponentials by \eqref{eq:process}. This permits finite
expansions by \eqref{eq:joint} on the restricted region
and restoration of the full integrals for the limiting
terms. The tail estimates remain negligible after summing
over polynomially many frequencies.

\section{The limiting process}\label{sec:process}

\begin{proof}[Proof of Theorem~\ref{thm:field}]
By \eqref{eq:joint}, every fixed mixed moment of the
$\cY_{y,j}$ converges to the corresponding moment of the
$\cY_j$. Indeed the singleton factors and the factors
$\exp\Gamma_{il}$ give precisely the Gaussian exponential
formula and the higher interactions tend to zero.
Proposition~\ref{prop:reduction} and Cauchy's inequality
give the assertion about the arithmetic first and second
moments. For the one-frequency moments the estimates are
uniform because the differences of frequencies vanish.

\subsect{Three integrals}
The mean follows by inverting $e^{K(z)}=\E e^{z(Z-Z')}$.
For two unconjugated factors at the same frequency,
\begin{equation}\label{eq:pseudo}
 \E\exp(G_j(z)+G_j(w))
              =\exp(2K(z)+2K(w)-K(z-w)).
\end{equation}
Indeed, integrate $(a_z+a_w)(b_z+b_w)$ against $\dd v/v$.
There is no contribution above 1. In the integral against
$\wh g(z)\wh g(w)$ move both lines from real part 1 to 0.
The function in \eqref{eq:pseudo} is entire in both variables,
and \eqref{eq:Kdecay} and the rapid decrease of the tests
justify the moves. This gives \eqref{eq:constant}.

With the second factor conjugated, let $s=z+\ov w$.
The logarithm given by the Gaussian exponential formula is
\begin{align*}
 K(z)+K(\ov w)+
       \int_0^\infty(a_z\ov{a_w}+b_z\ov{b_w})\frac{\dd v}{v}
   &=K(s)+\int_1^\infty e^{-sv}\frac{\dd v}{v}\\
   &=\int_0^1(e^{sv}-1)\frac{\dd v}{v}-\gamma-\log s .
\end{align*}
In the last identity $\Real s>0$ and the branch is real on
the positive axis. The identity follows by differentiation
in $s$ and the usual integral for Euler's constant.
Exponentiating gives
\[
  e^{-\gamma}\frac{\E e^{sZ}}s
      = e^{-\gamma}\int_{\R}e^{sv}\Prob(Z\ge v)\dd v.
\]
Double inversion proves \eqref{eq:tail}. These integrals
are absolutely justified by the exponential moments of
$Z$ and the tests on the lines of integration.

\subsect{Convergence in law}
We give a separate approximation argument because moment
determinacy of the exponentials has not been assumed.
Consider a fixed finite list of frequencies and tests.
In the model, for any fixed $z$ with $\Real z=1$ the
logarithm of $F_{y,j}(z)$ differs from the sum of
\eqref{eq:degree} by $o(1)$ in $L^2$. The means of the
remainders sum to $O_z(S^{-1})$ and the sum of their
variances is $O_z(S^{-2})$ by \eqref{eq:logsmall} and
\eqref{eq:bias}. Truncate the linear sums to
$\epsilon\le u_p\le A$. Their joint limit for any finite
list of points $z$ is the corresponding truncation of
\eqref{eq:G} to $[\epsilon,A]$. This follows from the
independent triangular array central limit theorem. The
largest coefficient tends to zero, the means tend to zero
and the covariances converge by the prime sum comparison
in Lemma~\ref{lem:joint}. The contribution outside the
band has $L^2$ norm tending to zero as $\epsilon\downarrow0$,
$A\uparrow\infty$, uniformly in the limit superior in $X$
on compact sets of heights. For this use
$O_z(v)$ near zero and $O(e^{-v})$ at infinity.

Here are details on passing these approximations through
exponentiation and integration. On each compact set of
heights the real and imaginary parts of the centered
logarithms and of the truncated linear sums have uniformly
bounded exponential moments of every fixed order. This
follows by the bounded-variable exponential inequality at
each prime, since the sums of squared bounds in
\eqref{eq:logsmall} are uniformly bounded there by
\eqref{eq:small}. The means are bounded by
\eqref{eq:bias} and \eqref{eq:logsum}. Hence the preceding
$L^2$ errors for the logarithms can be made small in
$L^2$ after exponentiation as well, by uniform
integrability. We may first discard large heights by
\eqref{eq:ptail}, and on a compact set approximate the
integral of the exponentiated band sums by a finite
quadrature in $L^2$. Indeed their $t$-derivatives before
exponentiation have uniformly bounded fourth moments on
the band, since differentiation multiplies the exponential
coefficients by $\pm i u_p$. H\"older gives an $L^2$
bound for the derivatives after exponentiation. The same
arguments apply to \eqref{eq:G}.

Taylor polynomials of fixed large degree now approximate
the exponentials at the quadrature points to any specified
$L^2$ accuracy, uniformly for large $X$, again by the
exponential moments. Thus we have a polynomial in the
band sums approximating $\cY_{y,j}$, and the same polynomial
in the Gaussian integrals approximating $\cY_j$.
For the arithmetic band sums all fixed joint moments
transfer by Lemma~\ref{lem:mono}, since the primes are
at most $y^A=X^{o(1)}$, with coefficient mass $X^{o(1)}$
at each fixed order. Their moments in the independent
model converge by the exponential bounds. The Gaussian
vector is moment determinate, so the arithmetic band sums
converge in law to it.

Finally the mean square difference between the polynomial
in the band sums and $Q_j$ transfers by
Lemma~\ref{lem:mono}, with $\sigma$ small and the additional
sizes and masses $X^{o(1)}$. In the model this difference
is small by \eqref{eq:lmodel} and the construction. With
\eqref{eq:l2} this proves the desired convergence, for
example by testing against bounded Lipschitz functions
and letting the approximation errors tend to zero.
\end{proof}

\section{A bound for all linear combinations of the squares}\label{sec:square}

For $l=1,2$ put $\mu_1=m(g)$, $\mu_2=M(g)$ and set
\[
  Z_j^{(l)}=\cY_j(g)^l-\mu_l,\qquad
  Z_{y,j}^{(l)}=\cY_{y,j}(g)^l-\E\cY_{y,j}(g)^l .
\]
We will use both the covariance and the second moment
without conjugation of these centered variables.

\begin{lem}\label{lem:compare}
For $1\le j,k\le N\le S^{2-\delta}$ and $l=1,2$,
\begin{align}
  \E\cY_{y,j}^l&=\mu_l+O_g(S^{-1}),\label{eq:localmean}\\
  \E Z_{y,j}^{(l)}\ov{Z_{y,k}^{(l)}}-\E Z_j^{(l)}\ov{Z_k^{(l)}}
   &\ll_g \frac1{S(1+|j-k|)}+\Delta_S .\label{eq:localcov}
\end{align}
The second estimate holds also on removing both conjugation
bars.
\end{lem}
\begin{proof}
Before integration apply Lemma~\ref{lem:joint} to two
groups of $l$ indices. The product of the singleton and
within-group factors for a group of size $l$ differs
from its Gaussian counterpart by $O(T^C/S)$, proving
\eqref{eq:localmean}. After centering, the product of the
two group expectations is multiplied by
\[
           \prod_{J\ \text{meeting both groups}}(1+H_J)-1.
\]
By \eqref{eq:pair}--\eqref{eq:decay} this is
$O(T^C/(1+|j-k|))$ and differs from the corresponding
Gaussian expression by $O(T^C\Delta_S)$. For the latter
replace pair factors by $\exp\Gamma_{il}$, higher factors
by 1. This proves \eqref{eq:localcov} after integration.
\end{proof}

\subsect{The linear part}
For a list $\mathbf z=(1+it_1,\ldots,1+it_l)$ let
\[
  a_{\mathbf z}=\sum_i a_{z_i},\quad
  b_{\mathbf z}=\sum_i b_{z_i},\quad
  M_{\mathbf z}=\E\exp\left(\sum_iG_0(z_i)\right),\quad
  \dd\nu(\mathbf z)=\prod_i\wh g(1+it_i)\frac{\dd t_i}{2\pi}.
\]
The projection of $Z_j^{(l)}$ onto the closed complex
linear span of the centered real Gaussian integrals is
\begin{align}
 P_j^{(l)}&=\int_0^\infty\!
   \left(A_l(v)e^{ijv}\dd W(v)+
             B_l(v)e^{-ijv}\dd\ov W(v)\right),\label{eq:project}\\
 (A_l,B_l)&=\int M_{\mathbf z}
                 (a_{\mathbf z},b_{\mathbf z})\dd\nu(\mathbf z).
                       \label{eq:AB}
\end{align}
Indeed, for centered jointly Gaussian complex linear forms
$G,G'$ the identity
$\E[e^G G']=\E[e^G]\E[GG']$ follows by differentiating
the Gaussian exponential formula. It gives the projection
first at fixed heights and then by integration. This is
the first Gaussian chaos in the terminology of~\cite{Janson}.
Both coefficients are bounded, $O_g(v)$ as $v\downarrow0$
and $O_g(e^{-v})$ at infinity, since $|M_{\mathbf z}|$ is
bounded and the tests absorb all fixed powers of the
heights. They are continuous away from 1.

Let $E_j^{(l)}=Z_j^{(l)}-P_j^{(l)}$. Then
\begin{equation}\label{eq:remainder}
    \left|\E E_j^{(l)}\ov{E_k^{(l)}}\right|
       +\left|\E E_j^{(l)} E_k^{(l)}\right|
          \ll_g (1+|j-k|)^{-2}.
\end{equation}
In fact, for the two groups of Gaussian exponentials write
$\Gamma$ for the sum of all cross contractions. The
covariance integrand after removal of the projection is
the product of the two group means times
$e^\Gamma-1-\Gamma$, with the indicated conjugations.
The means are bounded,
$|\Gamma|\ll\log(2T)$ and $|\Gamma|\ll T^C/(1+|j-k|)$
by the proof of Lemma~\ref{lem:joint}. Taylor's formula
gives \eqref{eq:remainder} after integration.

\begin{lem}\label{lem:op}
For $l=1,2$ and any finite sequence of coefficients $b_j$,
\begin{equation}\label{eq:op}
              \E\left|\sum_j b_j Z_j^{(l)}\right|^2
                                    \ll_g \sum_j|b_j|^2 .
\end{equation}
This holds also for $Z_{y,j}^{(l)}$ on $1\le j\le N$
in the range of Lemma~\ref{lem:compare}.
\end{lem}
\begin{proof}
The contribution of the remainder follows from
\eqref{eq:remainder} by summing along each diagonal and
applying Cauchy's inequality. For the projection the
second moment on the left is
\[
  \int_0^\infty\left(
  |A_l(v)|^2\left|\sum_j b_j e^{ijv}\right|^2+
  |B_l(v)|^2\left|\sum_j b_j e^{-ijv}\right|^2\right)\frac{\dd v}{v}.
\]
The densities $|A_l(v)|^2/v$ and $|B_l(v)|^2/v$,
extended by zero at nonpositive $v$, have bounded
periodizations modulo $2\pi$. Parseval proves
\eqref{eq:op}. Finally the absolute sum of the errors in
\eqref{eq:localcov} in each row or column is
$O_g(\log(2N)/S+N\Delta_S)=o(1)$.
\end{proof}

\subsect{Proof of Theorem~\ref{thm:bessel} at power 2}
Take $\sum|b_j|^2=1$. In \eqref{eq:dual} extract the
common sign by \eqref{eq:Y}, and use \eqref{eq:l1} to
replace $Y_j^2$ by $Q_j(\chi_n)^2$. The total error in
$L^1$ is $O(\sqrt N\log(2S)/S)=o(1)$. Bound the resulting
$L^1$ norm by $L^2$. The square of that norm transfers to
the model with $\cY_{y,j}^2$ by
Proposition~\ref{prop:reduction}, at cost
$O(N(X^{-\eta}+e^{-\eta H}))=o(1)$. By \eqref{eq:localmean}
we can use the exact model means in place of $M(g)$ at a
cost $O(\sqrt N/S)$ in norm. Lemma~\ref{lem:op} gives
the desired bound.
\hfill$\square$

\section{Changing the phase}\label{sec:phase}

We first estimate a matrix in the independent model.
In this section phases in expectations $\E$ are evaluated
at $\xi$. Write
\[
  B_{j,k}(\tau)=\E\!\left[\Psi_j^\tau\ov{\Psi_k^\tau}
                   \cY_{y,j}^2\ov{\cY_{y,k}^2}\right],
       \qquad
  D(h)=\sum_{p\le y}\frac{1-\cos(h u_p)}p .
\]
The real argument $h$ in $D(h)$ here is a frequency difference.

\begin{lem}\label{lem:twist}
For $|\tau|\le B$ we have
\begin{equation}\label{eq:twist}
           |B_{j,k}(\tau)|\ll_{g,B}\exp(-2\tau^2 D(j-k)).
\end{equation}
If $\tau=o(1)$ then, uniformly for $1\le j,k\le N$ in
the range of Theorem~\ref{thm:window},
\begin{align}
 B_{j,k}(\tau)
     &=e^{-2\tau^2 D(j-k)}
                     \E[\cY_{y,j}^2\ov{\cY_{y,k}^2}]+o(1),\label{eq:btwo}\\
 \E[\Psi_j^\tau\ov{\Phi^\tau}\cY_{y,j}^2]
     &=e^{-\tau^2 D_0(j)}\E\cY_{y,j}^2+o(1),\label{eq:bone}\\
 D_0(j)&=\sum_{p\le y}
         \frac{|e^{ij u_p}-\ind_{u_p\le1/N}|^2}p .\nonumber
\end{align}
\end{lem}

\begin{proof}
Fix first the four heights for the factors of $F$ in
$B_{j,k}$. With $T$ as before, put
$A_p=e^{ij u_p}-e^{ik u_p}$ for $p\le y$. The logarithm
of the extra phase at $p$ has first degree
\[
              \frac{\tau}{\sqrt p}(\xi_p A_p-\ov{\xi_p}\ov{A_p}).
\]
Its mean including higher degrees is $O_B(|\tau|p^{-3/2})$
by \eqref{eq:bias}. Half the expected square of its first
degree is
\begin{equation}\label{eq:contraction}
          -\frac{\tau^2|A_p|^2}p+O_D(\tau^2 p^{-2}).
\end{equation}
The negative sign is essential here.

For detail, let $L_p$ be the sum of the four logarithms
before the extra phase, and $J_p$ the extra logarithm.
For $p\le y$ the bound $\min(Tu_p,1)/\sqrt p$ holds up
to a constant for each original logarithm by
\eqref{eq:logsmall} and the absolute geometric series.
Together with \eqref{eq:bias} this gives
\[
 \E e^{L_p}=1+O_D\big(p^{-3/2}+\min(Tu_p,1)^2/p\big).
\]
Since $|J_p|\ll_B|\tau|/\sqrt p$, Taylor expansion of
$e^{J_p}$ and \eqref{eq:contraction} yield
\begin{equation}\label{eq:extra}
 \E e^{L_p+J_p}
   =\E e^{L_p}\exp(-\tau^2|A_p|^2/p)
      +O_{B,D}\left(|\tau|\left(p^{-3/2}
                                      +\frac{\min(Tu_p,1)}p\right)\right).
\end{equation}
For $p>y$ there is no extra phase, and the product of
the moduli of the local expectations is bounded by the
argument of Lemma~\ref{lem:prod}. Below $y$, after
multiplication by $\exp(\tau^2|A_p|^2/p)$,
\eqref{eq:extra} bounds the product of the moduli by
$O_B(T^{C_B})$, by \eqref{eq:small}. As
$|A_p|^2=2(1-\cos((j-k)u_p))$, integration gives
\eqref{eq:twist}.

The same estimates apply to arbitrary subsets of the
primes, so telescoping in \eqref{eq:extra} costs
$O_B(|\tau| T^{C_B})$ after increasing the exponent.
This proves \eqref{eq:btwo}. For \eqref{eq:bone} use two
factors and replace $A_p$ by
$e^{ij u_p}-\ind_{u_p\le1/N}$. No logarithm of a local
expectation needs to be taken in this argument.
\end{proof}

\subsect{Two prime sums}
Uniformly for integer $h$ in the indicated ranges,
\begin{equation}\label{eq:D}
  D(h)=
  \begin{cases}
     \log(1+|h|)+O(1),& |h|\le S,\\
     \log S+O(1+\log\log S),& S<|h|\le S^2 .
  \end{cases}
\end{equation}
For the first line the derivative of
$1-\cos(h\log x/S)$ with respect to $\log x$ is bounded.
Partial summation with the prime number theorem as in
Lemma~\ref{lem:joint} gives the integral
$\int_0^1(1-\cos(hv))\dd v/v$ with error $O(1)$, the
lower interval up to $\log 2/S$ costing $O(1)$ as well.
Integrate by parts for $|h|v\ge1$. For the second line
first discard $\log p\le(\log S)^4$ at cost
$O(1+\log\log S)$ by Mertens' estimate. For the remaining
primes the comparison to the integral has negligible
error. The cosine integral is bounded by integration by
parts since $|h|(\log S)^4/S>1$.
Finally, uniformly in $1\le j\le N$,
\begin{equation}\label{eq:D0}
                      D_0(j)=\log R+O(1).
\end{equation}
Below $u_p=1/N$ the bound $|e^{ij u_p}-1|\le Nu_p$
and partial summation give $O(1)$ for the sum in
\eqref{eq:bone}. Above that point sum $1/p$ by Mertens'
estimate, allowing $y^{1/N}<2$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:bessel}]
Take $\tau=\alpha-2\ne0$, so $|\tau|\ge1$.
After the sign is extracted from \eqref{eq:dual}, the
argument at the end of Section~\ref{sec:square} again
reduces the bound to the second moment in the model,
now without centering. Its matrix is $B_{j,k}(\tau)$.
The contribution to each absolute row sum from
$|j-k|\le S$ is bounded by a constant times
$\sum_{h\ge0}(1+h)^{-2}$ by \eqref{eq:twist} and
\eqref{eq:D}. The remainder is
$O_\tau(NS^{-2}(1+\log S)^{C_\tau})=o(1)$.
This proves the result by the row and column sum bound.
\end{proof}

\subsect{A bound for real powers}
For $N\le S$ the same row estimate gives, for any real
$|\tau|\le B$,
\begin{equation}\label{eq:realpower}
         \sum_{j=1}^N|\EX a_n V_{2+\tau,j}|^2
             \ll_{g,B}\sum_{h=0}^{N-1}(1+h)^{-2\tau^2},
                \qquad |a_n|\le1.
\end{equation}
Indeed use the first line of \eqref{eq:D} in the same
noncentered matrix, including now $\tau=0$. Thus for
$|\tau|>1/\sqrt2$ fixed the bound is independent of $N$
already on this shorter range. For $\tau$ tending to
zero the right side can be of order $N$. The next
calculation gives an asymptotic on the transition scale.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
Extract $\lambda(n^2+1)\Phi^\tau$ from the difference.
By \eqref{eq:l1} and Proposition~\ref{prop:reduction}
it suffices to show
\[
 \left\|\frac1N\sum_{j=1}^N
       \Psi_j^\tau\ov{\Phi^\tau}\cY_{y,j}^2
             -M(g)R^{-\tau^2}\right\|_2=o(1).
\]
Indeed, use the $L^1$ error for the replacement by
polynomials, then transfer the second moment of their
difference from the deterministic target. All phase
factors have bounded real powers.

Along any sequence $|\tau|\le B$ we may pass to a
subsequence on which $\tau^2\log R$ is bounded or tends
to infinity. For fixed $\epsilon>0$ the pairs with
$|j-k|\ge\epsilon N$ have
$D(j-k)=\log R+o(\log R)$ uniformly by \eqref{eq:D}.
The remaining pairs contribute $O_g(\epsilon+1/N)$
to the second moment of the average by the uniform
fourth moment bound. If $\tau^2\log R\to\infty$,
\eqref{eq:twist} proves the assertion.

In the bounded case $\tau\to0$, and \eqref{eq:bone},
\eqref{eq:D0} and \eqref{eq:localmean} give
$M(g)R^{-\tau^2}+o(1)$ for the mean. For the separated
pairs, \eqref{eq:btwo}, Lemma~\ref{lem:compare} and
\eqref{eq:project}--\eqref{eq:remainder} give
\[
           B_{j,k}(\tau)=|M(g)|^2R^{-2\tau^2}+o(1).
\]
Here the covariance of the linear parts tends to zero
by the Riemann--Lebesgue lemma. Letting $\epsilon$
decrease proves the claim upon expanding the square.
The subsequence argument gives the stated uniformity.
\end{proof}

\section{Fluctuations of the recovered root number}\label{sec:normal}

For a centered complex random variable $V$, write
$v=\E|V|^2$ and $p=\E V^2$. The covariance matrix of
$(\Real V,\Imag V)$ is
\begin{equation}\label{eq:matrix}
          \mathcal M(v,p)=\frac12
            \begin{pmatrix}v+\Real p&\Imag p\\
                            \Imag p&v-\Real p\end{pmatrix}.
\end{equation}
We first calculate this matrix for the limiting process
and then prove normality in the arithmetic limit.

\subsect{A positive contribution}
For $l=1$ the functions in \eqref{eq:AB} are
\begin{align*}
 A_1(v)&=(m(g)-m(g(\cdot+v)))\ind_{v\le1},\\
 B_1(v)&=m(g(\cdot-v))-m(g)\ind_{v\le1}.
\end{align*}
This follows by inversion, using $\E\exp G_j(z)=\exp K(z)$.
Put $E_j=E_j^{(1)}$ as in \eqref{eq:remainder}, and set
\begin{equation}\label{eq:limitmatrix}
 v_g=2\pi\sum_{k\ge1}\frac{|B_1(2\pi k)|^2}{2\pi k}
         +\sum_{h\in\Z}\E E_h\ov{E_0},\qquad
 p_g=\sum_{h\in\Z}\E E_h E_0 .
\end{equation}
These are absolutely convergent. We claim that the limiting
matrix in Theorem~\ref{thm:clt} is
$\mathcal M(v_g,p_g)/m(g)^2$.

Indeed consider $N^{-1/2}\sum_{j=1}^N Z_j^{(1)}$.
The remainder gives the two sums over $\Z$ by stationarity
and \eqref{eq:remainder}. It is orthogonal to the linear
terms, including their conjugates. By \eqref{eq:project}
the second moment with conjugation of the linear part is
the integral of
\[
           \frac1N\left|\sum_{j=1}^N e^{ijv}\right|^2
\]
against $(|A_1|^2+|B_1|^2)\dd v/v$ on $(0,\infty)$.
The density, extended by zero to the negative axis, has
periodization continuous at 0. Its value from $v=0$
vanishes, and at positive multiples of $2\pi$ only
$B_1$ contributes. Fej\'er's theorem gives the first
series in $v_g$, with the factor $2\pi$ for the
unnormalized integral. Without conjugation the density
is $2A_1B_1/v$, and the limit is zero by its support
and behavior at 0. Since $m(g(\cdot-v))>0$ for every
$v$ by the support of the Dickman difference, this
linear part contributes a strictly positive multiple
of the identity matrix. The remainder contributes a
positive semidefinite matrix.

\subsect{Higher cumulants in the independent model}
We prove convergence of all mixed moments of
\begin{equation}\label{eq:sum}
                 \frac1{\sqrt N}\sum_{j=1}^N(\cY_{y,j}-m(g))
\end{equation}
to those of the centered Gaussian with matrix
$\mathcal M(v_g,p_g)$. The mean is $O_g(\sqrt N/S)$ by
\eqref{eq:localmean}, and the second cumulants converge
by \eqref{eq:localcov} and \eqref{eq:limitmatrix}.
For a joint cumulant of order $r\ge3$ choose either
orientation at each of the $r$ labels. Cumulants are
multilinear and constants in any slot give zero.
Before integrating take the $F_i$ of
Lemma~\ref{lem:joint}. Their joint cumulant is
\begin{equation}\label{eq:connected}
    \left(\prod_i c_i\right)
       \sum_{\mathcal H\ \mathrm{connected}}
                         \prod_{J\in\mathcal H}H_J ,
\end{equation}
where $\mathcal H$ is a set of subsets of $[r]$ of
cardinality at least two, covering and connecting all
labels. Indeed expanding the product in \eqref{eq:joint}
gives all such choices without the connectivity restriction,
including isolated vertices. The contribution factors over
the connected components. Grouping by their partition
is the moment--cumulant recursion, proving
\eqref{eq:connected}. The argument treats repeated indices
$j_i$ as different labels.

For a fixed connected choice sum the product over
$j_1,\ldots,j_r\in[1,N]$, with normalization $N^{-r/2}$.
We suppress factors polynomial in $T$, integrable as
explained after Lemma~\ref{lem:joint}. If every edge is
a pair, retain a spanning tree and bound the other edges
by constants. Summing from the leaves using
\eqref{eq:decay} and \eqref{eq:pair} gives
\[
                       O_r(N^{1-r/2}\log^{r-1}(2N))=o(1).
\]
Otherwise start with an edge of size $m\ge3$. Add edges
which meet the covered vertices and contain new vertices
until all vertices are covered, using connectivity.
Other edges are bounded by constants. Sum over the new
vertices in the reverse order of addition, assigning each
vertex its factor $N^{-1/2}$. An added pair costs
$O(\log(2N)/\sqrt N)$. An added edge of size $l\ge3$
with $k<l$ new vertices costs $O(N^{k/2}S^{-l})$
by \eqref{eq:hyper}. Finally the initial edge costs
$O(N^{m/2}S^{-m})=o(1)$ since $N\le S^{2-\delta}$.
The number of connected choices depends only on $r$.
This proves the assertion about all cumulants, hence all
mixed moments of \eqref{eq:sum}.

\subsect{Returning to the long sums}
Consider any fixed real linear functional on the complex
plane, including an arbitrary fixed Fourier parameter
in this functional. In its characteristic function for
$N^{-1/2}\sum(Y_j-m(g))$, replace $Y_j$ by $Q_j(\chi_n)$.
This costs $O(\sqrt N\log(2S)/S)=o(1)$ by \eqref{eq:l2}.
For a given $k\ge1$ take $\sigma$ small enough to transfer
moments through order $2k$. By
Proposition~\ref{prop:reduction}, every such moment of the
normalized polynomial sum differs by $o(1)$ from the
corresponding moment of \eqref{eq:sum}. Even the sum of
the absolute errors is
$O_k(N^k(X^{-\eta}+e^{-\eta H}))=o(1)$.
Apply Taylor's formula to degree $2k-1$ for the
characteristic function. The limit superior of the absolute
remainder is bounded by the $2k$-th absolute moment of
the real Gaussian projection divided by $(2k)!$, which
tends to zero as $k\to\infty$. This proves convergence in
law while allowing different polynomials for different $k$.
Using \eqref{eq:l2} once more gives convergence of the
second moments by Cauchy's inequality.

Now divide by $m(g)$ in view of \eqref{eq:I}. The second
assertion of \eqref{eq:recover} follows from the first by
\eqref{eq:sign} and
\[
  \EX|I_N^2-w_n^2|
           \le\|I_N-w_n\|_{2,X}\big(\|I_N-w_n\|_{2,X}+2\big).
\]
Omitting $C_n(ij)$ for $N=o(S^{2/3})$ changes the
normalized fluctuation by $O_g(N^{3/2}/S)$ in $L^2$
by \eqref{eq:l2}. This proves Theorem~\ref{thm:clt}.
\hfill$\square$

\section{A criterion using only small square divisors}\label{sec:sign}

For a positive integer $n$ write, uniquely,
\begin{equation}\label{eq:split}
       n^2+1=2^ed^2q,\qquad d\ \text{odd},\quad
       e\in\{0,1\},\quad q\ \text{odd and squarefree}.
\end{equation}
Use $\mathbb A_X$ for the uniform average over \emph{all}
$X<n\le2X$, with norm $\|\cdot\|_{r,\mathbb A}$.
We describe observations that only test divisibility by
small squares. Put
\begin{equation}\label{eq:bsmall}
 b_*=\max\{b\le S^3:b^2\mid n^2+1\},\qquad
 D_*=2^e b_*^2,\qquad q_*=(n^2+1)/D_* ,
\end{equation}
where $e$ is determined by the parity of $n$. As in
Section~\ref{sec:local} choose $h_*$ of norm $D_*$ with
$c_*=(n+i)/h_*$ primary. Form the symbol
$\chi_*=(\cdot/c_*)_4$ even if $q_*$ has square factors.
Use this symbol in place of $\chi_n$ in \eqref{eq:observation}
and $q_*$ and the parity of $\chi_*$ in \eqref{eq:gamma}.
Denote these quantities by $D_{*,j}$, $\Psi_{*,j}$ and
$C_*(ij)$. Set
\[
  \Pi_S(z)=
  \begin{cases}
     z,& |z|\le\sqrt S,\\
     \sqrt S\,z/|z|,& |z|>\sqrt S ,
  \end{cases}
  \qquad U_*=(-1)^e h_*/|h_*|.
\]
Define
\begin{align}
 V_{\alpha,j}^*&=U_*\,\Psi_{*,j}^\alpha
              \big(\ov{C_*(ij)}\Pi_S(D_{*,j})\big)^2,\label{eq:Vstar}\\
 I_N^*&=\frac1{Nm(g)}\sum_{j=1}^N
            \ov{C_*(ij)}\Psi_{*,j}\Pi_S(D_{*,j}).\label{eq:Istar}
\end{align}
For the target root number $w_n$ use the exact decomposition
\eqref{eq:split} and \eqref{eq:root}, with $w_n=1$ when $q=1$.
This root number is absent from both observations.

\begin{thm}\label{thm:all}
Under \eqref{eq:size} the bound \eqref{eq:bessel} holds
with $\EX,V_{\alpha,j}$ replaced by
$\mathbb A_X,V_{\alpha,j}^*$, with no restriction on the
sign term. Theorem~\ref{thm:window} also holds with the same
replacements and the subproduct $\Phi_*$ formed from $\Psi_{*,0}$.
Theorem~\ref{thm:clt} holds with
$\mathbb A_X,I_N^*$ and the same limiting covariance matrix.
For $N\le S^{2/3}$ the first two assertions allow the omission
of $C_*(ij)$, and for $N=o(S^{2/3})$ so does the third.
\end{thm}

For example, take $y=\log X$, $N=\lfloor\sqrt S\rfloor$
and $g$ as in the example of Section~\ref{sec:observation}.
Use $V_{2,j}^*$ without $C_*(ij)$. Then
\begin{equation}\label{eq:criterion}
 \sum_{n\le X}\lambda(n^2+1)=o(X)
 \quad\Longleftrightarrow\quad
         \frac1N\sum_{j=1}^N|\mathbb A_X V_{2,j}^*|^2=o(1).
\end{equation}
Indeed, by the first assertion, the square root of the
right hand average differs from
$M(g)|\mathbb A_X\lambda(n^2+1)|$ by $O(N^{-1/2})$.
Use $M(g)>0$ and dyadic subdivision. At any other fixed
integer power the right hand estimate already follows
from the theorem. The criterion requires cancellation
with one specific small-prime phase.

\begin{proof}[Proof of Theorem~\ref{thm:all}]
\subsect{The exceptional set}
For $2\le T\le X^{2/3}$,
\begin{equation}\label{eq:dtail}
          \mathbb A_X\ind_{d>T}\ll
                  \frac{\log(2T)}T+X^{-1/3+o(1)}.
\end{equation}
Up to $X^{2/3}$ sum $2^{\omega(d)}(1+X/d^2)$
and use $\sum_{d\le u}2^{\omega(d)}\ll u\log(2u)$.
Above $X^{2/3}$ use the unit argument of
Lemma~\ref{lem:mono} with $B=(n^2+1)/d^2$.
Thus even $N\mathbb A_X\ind_{d>S^3}=o(1)$.
Also $\mathbb A_X(\log(2D))^2\ll1$, for example by
dyadic summation.

\subsect{Uniformity of the polynomial reduction}
We list the dependence on $D$ for $d\le S^3$, where
$D\le2S^6$. Each class in the proof is admissible and
$Q_D\ll D^2$. The positive density in
Lemma~\ref{lem:mono} is $\gg1/Q_D$ and the unnormalized
counting errors there are uniform. The power saving in
\eqref{eq:mono} therefore persists, reducing its exponent
if necessary. The constancy of the bad places in
Lemma~\ref{lem:line} costs at most a polynomial in $D$.
In the full sum, the product over $p\mid 2D$ of
$(1-p^{-1/2-\eps})^{-2}$ is $D^{O(1)}$ up to an
absolute constant. In the squarefree sum the missing
local gains cost at most $\prod_{p\mid2D}p$. These
costs are absorbed in $X^\eps$. In \eqref{eq:multiplier}
we now have $q/X^2\asymp 1/D$. The prefactor can grow by
$O(\sqrt D)$, while the decay from the Fourier transform
applies at argument $\asymp DK/Z$.
The saving in \eqref{eq:junction} is unchanged up to
$X^\eps$.

At primes $p\mid2D$, treat the full Euler factors directly.
All these primes are $\le y$ for large $X$.
In Lemma~\ref{lem:prod} the logarithm of their total
modulus is bounded in absolute value by
\[
  \ll\sum_{p\mid2D}\frac{\min(T_0u_p,1)}{\sqrt p}
   \ll \min(T_0\log(2D)/S,\log(2D))\ll\log(2T_0).
\]
Here the first bound follows by the same subtraction degree
by degree in the real part as for the first degree, and
the last follows by splitting at $T_0=\sqrt S$.
This preserves the uniform moment estimates with an
integrable polynomial dependence on the shifts. In
\eqref{eq:reduced}, the additional term in the logarithmic
derivative is $O(\log(2D)/S)$ and the bound on the positive
real side for the conductor factor only improves up to
a constant. Thus \eqref{eq:l2}--\eqref{eq:lmodel} and
\eqref{eq:l1} hold uniformly.

\subsect{Uniformity of the matrix bounds}
In Lemma~\ref{lem:joint} the bad places now have deterministic
logarithms, with total absolute value
$\ll T\log(2D)/S$ by \eqref{eq:logsmall}. They affect
only singletons. The cost of the missing terms in the
prime comparison for the covariance is at most
$O(T^2(\log(2D))^2/S^2)$ by \eqref{eq:degree}.
Consequently \eqref{eq:localmean} and
\eqref{eq:localcov} hold with the factor $1/S$ replaced
by $\log(2S)/S$ and with the same $\Delta_S$. This still
gives a bounded operator norm and a negligible error
after multiplication of the mean error by $\sqrt N$.
For Lemma~\ref{lem:twist} we need only \eqref{eq:twist}.
Since the extra phases have modulus 1, use that bound
with $D(j-k)$ restricted to $p\nmid2D$, at a bounded cost
by the preceding modulus bound with $T_0=1$.
When $|j-k|\le\sqrt S$, the omitted terms cost
$O((\log(2D))^2/S)$ in $D(j-k)$. Otherwise omitting them
costs at most $O(1+\log\log(3D))$ by Mertens' estimate.
The resulting extra power of $\log(2S)$ in the bounds
for $|j-k|>\sqrt S$ is harmless, since before this
loss their absolute row sum is
$O_\tau(S^{-1/2}+NS^{-2}(1+\log S)^{C_\tau})$.
This proves the required uniform bounds for the integer
powers.

\subsect{The projection and the large squares}
When $d\le S^3$, we have $b_*=d$, the true character
and gamma factor are used, and $U_*=U_n+O(X^{-1})$.
On each such class, take the polynomial approximation in
Proposition~\ref{prop:reduction} with a bounded sixth
moment. Projection onto a disk commutes with multiplication
by a unit complex number. By distance to the disk,
\[
 \|D_j-\Pi_S(D_j)\|_{2,X}
   \le \|Y_j-Q_j(\chi_n)\|_{2,X}
            + \big\||Q_j(\chi_n)|\ind_{|Q_j(\chi_n)|>\sqrt S}\big\|_{2,X}
       \ll \log(2S)/S .
\]
For the last term use $|z|^2\ind_{|z|>\sqrt S}\le |z|^6/S^2$.
The change is $O(\log(2S)/S)$ in $L^1$ for each square
by Cauchy's inequality. Thus the projection costs $o(1)$
in \eqref{eq:dual} for unit coefficients and $o(1)$ in
$L^2$ for the normalized fluctuation of \eqref{eq:Istar}.

On $d>S^3$ no primitivity assumption on the new symbol is
needed. For instance $239^2+1=2\cdot13^4$. At any cutoff
for $b$ between 1 and 12 this gives $b_*=1$, $q_*=13^4$
and a principal symbol on the units. This finite example
illustrates the reason for distinguishing the modulus
$q_*$ from a conductor. In every case
$|V_{\alpha,j}^*|\le S$ and
$|I_N^*|\le\sqrt S/m(g)$. Even
$NS\mathbb A_X\ind_{d>S^3}=o(1)$ by \eqref{eq:dtail} and
$N\le S^{2-\delta}$. This suffices for \eqref{eq:dual},
\eqref{eq:window} and the second moment of the normalized
fluctuation, with or without the gamma factor.

\subsect{Combining the classes}
Apply \eqref{eq:dual} on each class with $d\le S^3$ and
add with the class probabilities. For \eqref{eq:I} the
second moment of the normalized error is bounded uniformly
on these classes by \eqref{eq:l2}, \eqref{eq:localmean}
and Lemma~\ref{lem:op} with $l=1$, in the uniform versions
just proved. As for fixed $D$, the second moment of the
polynomial sum transfers with a power saving up to the
$e^{-\eta H}$ error. For \eqref{eq:window} the mean
absolute value on each class is bounded uniformly by
\eqref{eq:l2}. We may therefore apply
Theorems~\ref{thm:window} and~\ref{thm:clt} first with $d$
bounded by a fixed constant. The finitely many classes have
probabilities with limits by Lemma~\ref{lem:mono} and
all have the same limit in Theorem~\ref{thm:clt}.
The remaining classes with $d\le S^3$ contribute arbitrarily
little by \eqref{eq:dtail} on increasing the fixed constant.
The preceding projection estimates prove the assertions
for the starred observations.

Finally on the shorter range of frequencies,
$|C_n(ij)-1|\ll j\log(2D)/S$. Use the bounded second moment
of $\log(2D)$, the uniform bound for $\|D_j\|_{2,X}$ on
each class with $d\le S^3$ and the calculation at the end of
Section~\ref{sec:normal} to obtain the assertions without
$C_*(ij)$.
\end{proof}

\subsect{The information used in the criterion}
The choice of $b_*,h_*$ and the symbol values at the
primes up to $y$ are determined by $n$ modulo
\[
      32\left(\operatorname{lcm}_{1\le b\le S^3} b\right)^2
                    \prod_{p\le y}p .
\]
Indeed this fixes $e$, $b_*$, the unit in $h_*$, and
$c_*$ modulo 16 and each of the odd primes up to $y$,
so \eqref{eq:reciprocity} and the supplements apply.
One may equally use $y=(\log X)^{1/2}$ in
\eqref{eq:criterion}, in which case this modulus is
$X^{o(1)}$. For large $X$ every $m$ occurring in the sum is odd
and coprime to $2D_*$. Put $\epsilon_m=(-1)^{(m-1)/2}$.
By quartic reciprocity, also with the zero convention,
\[
 \chi_*(m)=\chi_*(\epsilon_m)
        \pcs{(n+i)h_*^{-1}}{m},
\]
where the inverse is taken modulo $m$ in $\Z[i]$.
Thus adjoining the residues of $n$ at the primes
dividing $m$ suffices for $\chi_*(m)$. Even before projection, the joint periods
for two such $m$ can be much larger than the interval of
summation in $n$.

The expression on the right of \eqref{eq:criterion} uses
only squares of sums over one fixed range of rough integers.
The transformation used to compute \eqref{eq:tail} removes
a root number against its conjugate. On the right of
\eqref{eq:criterion} the two factors inside
$\mathbb A_X$ have the same orientation. Transforming both
of them by \eqref{eq:reduced} returns the very sign whose
mean is in question.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, writing, bibliography, code and internal
reviews. These are proposed proofs. No part is claimed to
have been verified and understood by a human.
The file \texttt{Conductors.lean} checks selected algebraic
identities and inequalities in Lean 4.35.0 with Mathlib at
\texttt{56a005855ea1}. The script \texttt{conductors\_checks.py}
compares the character conventions, Jacobi sums and Gauss
sums on finite examples. The estimates for long sums and
the limit theorems are outside these checks.

\end{document}